\documentclass[11pt]{amsart}
\usepackage[a4paper,textwidth=146mm,textheight=218mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[2]
\title[Spreading and symmetry in almost periodic media]{Spreading and symmetry for KPP equations in almost periodic media of arbitrary dimension}
\author[Yuanyang Hu]{YUANYANG HU}
\makeatletter
\let\originalsetauthors\@setauthors
\renewcommand{\@setauthors}{\originalsetauthors
  \par\nobreak\vskip 4pt
  {\centering\footnotesize
  SCHOOL OF MATHEMATICS AND STATISTICS, HENAN UNIVERSITY\\
  475004 KAIFENG, CHINA\par}}
\makeatother
\date{}
\begin{document}
\begin{abstract}
We consider uniformly elliptic Fisher--KPP equations with spatially almost periodic diffusion, advection and linearised reaction in arbitrary dimension. We prove convergence of the logarithmic rescaling and identify the compact convex set approached by every positive level set issuing from compactly supported initial data. The description permits signed propagation velocities and gives the asymptotic volume of the invaded region. When the product of the inverse diffusion matrix and the drift has symmetric distributional derivatives, its mean determines the ordering of the two signed endpoints of every line that meets the interior of the spreading set. Conjugation to a self-adjoint operator yields a reflection identity for the effective eigenvalue. We also compute opposite spreading speeds in two periodic shear models. One gives an exact dependence of their ordering on the reaction; the other gives the leading asymmetry for constant reaction. The proofs use approximate eigenfunctions, a logarithmic change of variables and explicit comparison arguments.
\end{abstract}
\maketitle

\section{Introduction and main results}
\label{sec:introduction}

How does advection determine which of two opposite rays is invaded faster? For a scalar KPP equation on the line, Liang and Zhou~\cite{LiangZhou2022} answered this question in terms of the mean of the ratio between advection and diffusion. In several space dimensions, the region reached by the solution has a geometry of its own. Its intersection with a line records propagation along that line, whereas its supporting hyperplanes record the extreme displacement in a prescribed direction. We determine both quantities and prove an exact comparison of the two endpoints of a line section when the vector field obtained by applying the inverse diffusion matrix to the advection has symmetric distributional derivatives.

Let $N\ge1$, let $\alpha\in(0,1)$, and let $|x|$ denote the Euclidean norm of $x\in\mathbb R^N$. For $R>0$ and $x\in\mathbb R^N$, write $B_R(x)=\{y\in\mathbb R^N:|y-x|<R\}$ and $B_R=B_R(0)$. We study
\begin{equation}\label{eq:main}
 \begin{cases}
 u_t=\operatorname{div}(A(x)\nabla u)+b(x)\cdot\nabla u+f(x,u)
   &\text{for }t>0,\ x\in\mathbb R^N,\\
 u(0,x)=u_0(x)&\text{for }x\in\mathbb R^N.
 \end{cases}
\end{equation}
Here $A(x)$ is a real symmetric $N\times N$ matrix and $b(x)\in\mathbb R^N$. For an integer $j\ge0$, $C_b^{j,\alpha}(\mathbb R^N)$ denotes the space of functions whose derivatives of order at most $j$ are bounded and whose derivatives of order $j$ are uniformly $\alpha$-H\"older continuous. Vector and matrix valued versions are understood componentwise. The notation $\|\cdot\|_\infty$ denotes the supremum norm, with the Euclidean norm for vectors and the operator norm for matrices. We assume
\begin{equation}\label{eq:regularity}
 A\in C_b^{1,\alpha}(\mathbb R^N),
 \qquad b\in C_b^\alpha(\mathbb R^N;\mathbb R^N),
\end{equation}
and fix constants $a_0,a_1>0$ such that
\begin{equation}\label{eq:ellipticity}
 a_0|\xi|^2\le \xi\cdot A(x)\xi\le a_1|\xi|^2
 \quad\text{for }x,\xi\in\mathbb R^N.
\end{equation}

A bounded continuous function on $\mathbb R^N$ is called Bohr almost periodic if it is a uniform limit of trigonometric polynomials with real frequencies. We impose this condition on the entries of $A$, their first derivatives, the components of $b$, and the function
\begin{equation}\label{eq:linear-reaction}
 c(x)=f_u(x,0)\quad\text{for }x\in\mathbb R^N.
\end{equation}
We assume that $f$ is uniformly $\alpha$-H\"older continuous in $x$ for $u\in[0,1]$, uniformly $C^{1,\alpha}$ in $u$ for $x\in\mathbb R^N$, and satisfies
\begin{equation}\label{eq:KPP}
 \begin{gathered}
 f(x,0)=f(x,1)=0\quad\text{for }x\in\mathbb R^N,\\
 \inf_{x\in\mathbb R^N}f(x,s)>0\quad\text{for }0<s<1,\\
 f(x,s)\le c(x)s\quad\text{for }x\in\mathbb R^N,\ 0\le s\le1.
 \end{gathered}
\end{equation}
All the stated uniform norms are finite. In particular, with
\begin{equation}\label{eq:reaction-constants}
 c_0=2\inf_{x\in\mathbb R^N}f(x,1/2),
 \qquad c_1=\sup_{x\in\mathbb R^N}c(x),
 \qquad L_0=\sup_{x\in\mathbb R^N,\,0\le s\le1}|f_u(x,s)|,
\end{equation}
we have $0<c_0\le c(x)\le c_1\le L_0$. The lower bound follows directly from \eqref{eq:KPP}. 
The spatial H\"older regularity of $c$ follows from the stated assumptions on $f$. Set $\gamma=\alpha^2/(1+\alpha)$. Uniform differentiability in $s$ and spatial H\"older continuity give a constant $C_1>0$ such that
\begin{equation}\label{eq:c-holder}
 |c(x)-c(y)|\le C_1s^\alpha+C_1\frac{|x-y|^\alpha}{s}
 \quad\text{for }0<s\le1\text{ and }x,y\in\mathbb R^N.
\end{equation}
For $0<|x-y|\le1$, choose $s=|x-y|^{\alpha/(1+\alpha)}$ in \eqref{eq:c-holder}. It follows that $c\in C_b^\gamma(\mathbb R^N)$. All linear elliptic estimates below use the common exponent $\gamma$.

The admissible initial data form the set
\begin{equation}\label{eq:data}
 \mathcal U_0=\{u_0\in C_c(\mathbb R^N):0\le u_0\le1,\ u_0\not\equiv0\},
\end{equation}
where $C_c(\mathbb R^N)$ denotes the continuous functions with compact support. For $u_0\in\mathcal U_0$, the solution of \eqref{eq:main} is the unique bounded function continuous up to $t=0$ and classical for $t>0$. The maximum principle gives $0<u(t,x)<1$ for $t>0$ and $x\in\mathbb R^N$.

\subsection{The spreading set}

Write $(\operatorname{div}A)_j=\sum_{i=1}^N\partial_iA_{ij}$, and define
\begin{equation}\label{eq:operators}
 \mathcal D=\operatorname{div}(A\nabla)+b\cdot\nabla,
 \qquad q=\operatorname{div}A+b,
 \qquad \mathcal L=\mathcal D+c.
\end{equation}
For $p\in\mathbb R^N$, the exponentially conjugated operator is
\begin{equation}\label{eq:twisted}
 \mathcal L_p\phi(x)=e^{p\cdot x}\mathcal L(e^{-p\cdot x}\phi)(x)
 \quad\text{for }x\in\mathbb R^N.
\end{equation}
The class of positive test functions used to define its effective eigenvalue is
\begin{equation}\label{eq:admissible}
 \mathcal A=\left\{\phi\in C^2(\mathbb R^N):
 \phi>0,\ \|\nabla\log\phi\|_\infty<\infty,\
 \lim_{|x|\to\infty}\frac{|\log\phi(x)|}{|x|}=0\right\}.
\end{equation}
Set
\begin{equation}\label{eq:k-definition}
 k(p)=\inf\{\lambda\in\mathbb R:
   \mathcal L_p\phi\le\lambda\phi\text{ in }\mathbb R^N
   \text{ for some }\phi\in\mathcal A\}
 \quad\text{for }p\in\mathbb R^N.
\end{equation}
We will prove the corresponding supremum characterisation and construct bounded approximate eigenfunctions. The spectral construction below proves that $k$ is finite and convex. Its Legendre transform and its zero sublevel set are
\begin{equation}\label{eq:I-W}
 I(v)=\sup_{p\in\mathbb R^N}\{p\cdot v-k(p)\},
 \qquad W=\{v\in\mathbb R^N:I(v)\le0\}.
\end{equation}
The value $I(v)$ is finite for every $v\in\mathbb R^N$.

For $\theta\in(0,1)$ and $t>0$, define the level set
\begin{equation}\label{eq:level-set}
 E_\theta(t)=\{x\in\mathbb R^N:u(t,x)\ge\theta\}.
\end{equation}
For nonempty compact sets $E,F\subset\mathbb R^N$, let
\begin{equation}\label{eq:hausdorff}
 d_H(E,F)=\max\left\{\sup_{x\in E}\operatorname{dist}(x,F),
                         \sup_{y\in F}\operatorname{dist}(y,E)\right\},
 \qquad \operatorname{dist}(x,F)=\inf_{y\in F}|x-y|.
\end{equation}
The notation $|E|$ denotes the Lebesgue measure of a measurable set $E$. For $t>0$, $tE=\{tx:x\in E\}$.

\begin{theorem}\label{thm:spreading}
Assume all the coefficient and reaction hypotheses stated above, including \eqref{eq:regularity}--\eqref{eq:KPP} and the specified almost periodicity. Let $u_0\in\mathcal U_0$, and let $u$ solve \eqref{eq:main}. The set $W$ in \eqref{eq:I-W} is a compact convex set with nonempty interior. Moreover,
\begin{equation}\label{eq:main-log-limit}
 -\frac1t\log u(t,tv)\to\max\{I(v),0\}
 \quad\text{locally uniformly for }v\in\mathbb R^N
 \text{ as }t\to\infty.
\end{equation}
For every compact set $K\subset\operatorname{int}W$,
\begin{equation}\label{eq:main-interior}
 \lim_{t\to\infty}\sup_{x\in tK}|u(t,x)-1|=0.
\end{equation}
For every $\eta>0$,
\begin{equation}\label{eq:main-exterior}
 \lim_{t\to\infty}
 \sup_{\operatorname{dist}(x/t,W)\ge\eta}u(t,x)=0.
\end{equation}
For every $\theta\in(0,1)$, the sets $E_\theta(t)$ are nonempty and compact for all sufficiently large $t$, and
\begin{equation}\label{eq:main-level-limits}
 d_H(t^{-1}E_\theta(t),W)\to0,
 \qquad t^{-N}|E_\theta(t)|\to|W|
 \quad\text{as }t\to\infty.
\end{equation}
The convergences in \eqref{eq:main-level-limits} are uniform for $\theta$ in compact subsets of $(0,1)$.
\end{theorem}

The set $W$ gives a description that remains meaningful for every magnitude of $b$. Its position follows from $k$ as well as its size. In particular, the signed velocity of a supporting hyperplane may have either sign. To record these velocities, let
\begin{equation}\label{eq:support}
 h_W(e)=\max_{v\in W}v\cdot e
 \quad\text{for }e\in\mathbb S^{N-1},
 \qquad \mathbb S^{N-1}=\{e\in\mathbb R^N:|e|=1\}.
\end{equation}
For $\theta\in(0,1)$ and all sufficiently large $t$, put
\begin{equation}\label{eq:extreme-projections}
 M_\theta(t,e)=\max_{x\in E_\theta(t)}x\cdot e,
 \qquad m_\theta(t,e)=\min_{x\in E_\theta(t)}x\cdot e.
\end{equation}
The support formula and its interpretation are
\begin{equation}\label{eq:support-formula}
 \begin{gathered}
 h_W(e)=\min_{\lambda>0}\frac{k(\lambda e)}{\lambda},
 \qquad h_W(e)+h_W(-e)>0,\\
 \frac{M_\theta(t,e)}t\to h_W(e),
 \qquad \frac{m_\theta(t,e)}t\to-h_W(-e)
 \quad\text{as }t\to\infty.
 \end{gathered}
\end{equation}
The limits are uniform in $e\in\mathbb S^{N-1}$. They follow from the convex geometry proved below and \eqref{eq:main-level-limits}.

\subsection{Comparison on opposite rays}

For a Bohr almost periodic scalar or vector valued function $g$, write
\begin{equation}\label{eq:mean}
 \mathcal M(g)=\lim_{R\to\infty}\frac1{(2R)^N}
                   \int_{[-R,R]^N}g(x+y)\,dy.
\end{equation}
The limit exists uniformly in $x$ and is independent of $x$. In the present model, define
\begin{equation}\label{eq:g-mu}
 g(x)=A(x)^{-1}b(x)\quad\text{for }x\in\mathbb R^N,
 \qquad \mu=\mathcal M(g).
\end{equation}
The inverse matrix exists by \eqref{eq:ellipticity}, and $g$ is almost periodic. The structural condition used for the comparison is
\begin{equation}\label{eq:closed}
 \partial_i g_j=\partial_j g_i\text{ in }\mathcal D'(\mathbb R^N)
 \quad\text{for }i,j\in\{1,\ldots,N\}.
\end{equation}
Here $\mathcal D'(\mathbb R^N)$ denotes the distributions. Thus \eqref{eq:closed} means
$\int_{\mathbb R^N}g_j\partial_i\zeta=\int_{\mathbb R^N}g_i\partial_j\zeta$
for every $\zeta\in C_c^\infty(\mathbb R^N)$. We will construct a function $\psi$ with
$\nabla\psi=g-\mu$ and $\psi(x)=o(|x|)$.

Let
\begin{equation}\label{eq:lambda-J}
 \lambda_0=k(\mu/2),
 \qquad J(v)=I(v)-\tfrac12\mu\cdot v
 \quad\text{for }v\in\mathbb R^N.
\end{equation}
For each $e\in\mathbb S^{N-1}$ for which $\mathbb R e$ meets $\operatorname{int}W$, define $a_e,b_e$ by
\begin{equation}\label{eq:line-section}
 W\cap\mathbb R e=\{se:a_e\le s\le b_e\},
 \qquad a_e<b_e,
\end{equation}
and set $\omega^+(e)=b_e$ and $\omega^-(e)=-a_e$. These numbers retain the sign of the two endpoint velocities. At sufficiently large times, also define
\begin{equation}\label{eq:line-level-endpoints}
 \ell_\theta(t,e)=\min\{s\in\mathbb R:u(t,se)\ge\theta\},
 \qquad r_\theta(t,e)=\max\{s\in\mathbb R:u(t,se)\ge\theta\}.
\end{equation}

When $\mu\ne0$, define $e_0=\mu/|\mu|$. For a real number $s$, $\operatorname{sgn}(s)$ denotes its sign, with $\operatorname{sgn}(0)=0$.

\begin{theorem}\label{thm:symmetry}
Under the assumptions of Theorem~\ref{thm:spreading}, suppose that \eqref{eq:closed} holds. Then
\begin{equation}\label{eq:main-reflection}
 k(p)=k(\mu-p)
 \quad\text{for }p\in\mathbb R^N,
\end{equation}
and
\begin{equation}\label{eq:main-dual-reflection}
 I(v)-I(-v)=\mu\cdot v
 \quad\text{for }v\in\mathbb R^N.
\end{equation}
The function $J$ is even and convex, and
\begin{equation}\label{eq:main-J-bound}
 \lambda_0=\min_{p\in\mathbb R^N}k(p),
 \qquad J(v)\ge-\lambda_0+\frac{|v|^2}{4a_1}
 \quad\text{for }v\in\mathbb R^N.
\end{equation}
For every $e$ satisfying \eqref{eq:line-section},
\begin{equation}\label{eq:main-sign-law}
 \operatorname{sgn}\bigl(\omega^-(e)-\omega^+(e)\bigr)
 =\operatorname{sgn}(\mu\cdot e),
 \qquad \omega^-(e)+\omega^+(e)>0.
\end{equation}
Moreover, for every such $e$ and every $\theta\in(0,1)$,
\begin{equation}\label{eq:main-line-limits}
 \frac{\ell_\theta(t,e)}t\to a_e,
 \qquad\frac{r_\theta(t,e)}t\to b_e
 \quad\text{as }t\to\infty.
\end{equation}
The position of $W$ is characterised as follows:
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.2em]
 \item If $\lambda_0>0$, then $0\in\operatorname{int}W$.
 \item If $\lambda_0=0$, then $0\in\partial W$, $\mu\ne0$, and
 $W\cap\{v:\mu\cdot v=0\}=\{0\}$.
 \item If $\lambda_0<0$, then $\mu\cdot v\le2\lambda_0<0$ for every $v\in W$.
\end{enumerate}
The equality $W=-W$ holds if and only if $\mu=0$. If $\mu\ne0$, then
\begin{equation}\label{eq:main-support-bias}
 h_W(-e_0)>h_W(e_0).
\end{equation}
\end{theorem}

In dimension one, condition \eqref{eq:closed} holds automatically. With $A=a$, formula \eqref{eq:g-mu} becomes
\begin{equation}\label{eq:one-dimensional-mean}
 \mu=\lim_{R\to\infty}\frac1R\int_0^R\frac{b(s)}{a(s)}\,ds.
\end{equation}
Theorem~\ref{thm:symmetry} then gives the signed speed comparison of Liang and Zhou~\cite{LiangZhou2022}. Theorem~\ref{thm:spreading} gives their expanding interval as the one-dimensional instance of $tW$. In every dimension, \eqref{eq:main-sign-law} compares the line section specified in \eqref{eq:line-section}. Formula \eqref{eq:support-formula} describes the supporting hyperplanes of the same set.

The same spectral estimate gives a sufficient condition for invasion in every direction that depends only on the mean $\mu$ and the ellipticity bound.

\begin{corollary}\label{cor:mean-smallness}
Under the assumptions of Theorem~\ref{thm:symmetry},
\begin{equation}\label{eq:mean-smallness}
 \lambda_0\ge k(0)-\frac{a_1|\mu|^2}{4}
 \ge\inf_{x\in\mathbb R^N}c(x)-\frac{a_1|\mu|^2}{4}.
\end{equation}
If $a_1|\mu|^2<4\inf_{x\in\mathbb R^N}c(x)$, then $0\in\operatorname{int}W$ and both $\omega^+(e)$ and $\omega^-(e)$ are positive for every $e\in\mathbb S^{N-1}$.
\end{corollary}

\subsection{Two periodic shear equations}

The dependence of the opposite speeds on the reaction can be computed explicitly in a two-dimensional shear. Let $N\ge2$, let $e_1=(1,0,\ldots,0)$, and write $x=(x_1,y,z)$ with $z\in\mathbb R^{N-2}$, and omit $z$ when $N=2$. Fix $r_0>0$, $\eta\in(-r_0,r_0)$, and $\epsilon\in\mathbb R$. Consider
\begin{equation}\label{eq:shear-model}
 u_t=\Delta u+\epsilon\cos y\,u_{x_1}
       +(r_0+\eta\cos y)u(1-u)
 \quad\text{for }t>0,\ x\in\mathbb R^N.
\end{equation}
Let $\mu_1(s)$ denote the principal eigenvalue of
\begin{equation}\label{eq:cosine-eigenvalue}
 \varphi''+s\cos y\,\varphi=\mu_1(s)\varphi,
 \qquad \varphi(y+2\pi)=\varphi(y)>0
 \quad\text{for }y\in\mathbb R.
\end{equation}
The period cell is $[0,2\pi]^N$. Its average drift is zero. Define
\begin{equation}\label{eq:shear-speeds}
 c_+=\min_{p>0}\frac{p^2+r_0+\mu_1(\eta-\epsilon p)}p,
 \qquad
 c_-=\min_{p>0}\frac{p^2+r_0+\mu_1(\eta+\epsilon p)}p.
\end{equation}

\begin{theorem}\label{thm:shear}
For every $u_0\in\mathcal U_0$, equation \eqref{eq:shear-model} has positive spreading velocities $c_+$ and $c_-$ along $e_1$ and $-e_1$, respectively. They are also the support values $h_W(e_1)$ and $h_W(-e_1)$. Their ordering is
\begin{equation}\label{eq:shear-sign}
 \operatorname{sgn}(c_--c_+)=\operatorname{sgn}(\eta\epsilon).
\end{equation}
The spreading set contains the closed ball of radius $2\sqrt{r_0}$ centred at the origin.
\end{theorem}

For a second example, fix $r>0$ and $\beta\in\mathbb R$, define
\begin{equation}\label{eq:two-mode-q}
 Q(y)=\cos y+\beta\cos2y\quad\text{for }y\in\mathbb R,
\end{equation}
and consider
\begin{equation}\label{eq:two-mode-model}
 u_t=\Delta u+\epsilon Q(y)u_{x_1}+ru(1-u)
 \quad\text{for }t>0,\ x\in\mathbb R^N.
\end{equation}
Let $c_+(\epsilon)$ and $c_-(\epsilon)$ be the two signed line-section speeds from \eqref{eq:line-section} for this equation and $e=e_1$. They are positive because its spreading set contains the closed ball of radius $2\sqrt r$ centred at the origin.

\begin{theorem}\label{thm:cubic}
For equation \eqref{eq:two-mode-model}, the functions $c_+(\epsilon)$ and $c_-(\epsilon)$ are real analytic for $\epsilon$ in a neighbourhood of zero and satisfy
\begin{equation}\label{eq:main-cubic}
 c_-(\epsilon)-c_+(\epsilon)
 =\frac{3\beta r}{4}\epsilon^3+O(\epsilon^5)
 \quad\text{as }\epsilon\to0.
\end{equation}
\end{theorem}

For fixed nonzero $\epsilon$, replacing $\eta$ by $-\eta$ in \eqref{eq:shear-model} reverses the ordering in \eqref{eq:shear-sign}. Equation \eqref{eq:two-mode-model} gives a constant reaction for which the first asymmetric term is cubic in the shear amplitude. These formulas specify the role of the spatial arrangement of the coefficients alongside the structural comparison in Theorem~\ref{thm:symmetry}.

\subsection{Background and the argument}

The homogeneous equation originates in the work of Fisher~\cite{Fisher1937} and Kolmogorov, Petrovskii and Piskunov~\cite{KPP1937}. Aronson and Weinberger~\cite{AronsonWeinberger1978} established multidimensional spreading results for homogeneous nonlinear diffusion. G\"artner and Freidlin~\cite{GartnerFreidlin1979} obtained propagation formulas in periodic and random media. The relation between logarithmic rescaling and a first-order Hamilton--Jacobi equation was developed by Evans and Souganidis~\cite{EvansSouganidis1989}.

For periodic environments, Weinberger~\cite{Weinberger2002} studied spreading and travelling waves through order-preserving evolution operators. Berestycki, Hamel and Nadirashvili~\cite{BHN2005} related minimal KPP front speeds to periodic elliptic eigenvalues. Berestycki, Hamel and Nadin~\cite{BHN2008} studied propagation sets for general heterogeneous equations and characterised spreading in space-time periodic media through linearised eigenvalues. Liang and Zhao~\cite{LiangZhao2010} developed an abstract theory for monotone evolution systems. Rossi~\cite{Rossi2017} gave a geometric proof of the Freidlin--G\"artner formula and treated several other reaction classes. These results provide the established setting for the spectral and convex-geometric formulas used here.

Berestycki and Nadin~\cite{BerestyckiNadin2012} studied one-dimensional heterogeneous monostable equations through generalised principal eigenvalues. Their monograph~\cite{BerestyckiNadin2022}, published in 2022, treats multidimensional and space-time heterogeneous spreading, including almost periodic environments. Liang and Zhou~\cite{LiangZhou2022}, also published in 2022, proved existence of signed spreading speeds for the one-dimensional almost periodic equation and the comparison \eqref{eq:one-dimensional-mean}. The present formulation keeps the signed velocities and expresses them through the full set $W$.

Almost periodic approximate correctors also occur in the homogenisation theory of Lions and Souganidis~\cite{LionsSouganidis2005}. We construct the required approximate eigenfunctions directly. Their uniform logarithmic derivative bounds follow from local elliptic estimates. Relative density of almost periods then gives convergence of the discounted equations. This proves equality of the upper and lower eigenvalue characterisations on the class \eqref{eq:admissible}.

For propagation, exponential comparison gives the lower bound for the logarithmic rescaling. A perturbed test function gives the reverse inequality through a scalar comparison along straight lines. An ordinary differential equation and an explicit diffusion estimate then yield convergence to one on compact subsets of $\operatorname{int}W$. This argument treats the location of $W$ directly. For symmetry, condition \eqref{eq:closed} produces a sublinear potential. Conjugation by that potential and integration against a decaying cutoff give \eqref{eq:main-reflection}. Convex duality then gives \eqref{eq:main-sign-law}.

The shear eigenvalue calculations are related to the variational treatment of periodic shear fronts by Nolen and Xin~\cite{NolenXin2005} and the study of directional speeds in stratified media by Liang and Matano~\cite{LiangMatano2014}. Nolen and Xin~\cite{NolenXin2009} also established a variational principle for KPP speeds in a one-dimensional random drift. The dependence of periodic principal eigenvalues on the arrangement of coefficients was studied by Nadin~\cite{Nadin2010}. We give every calculation needed for \eqref{eq:shear-sign} and \eqref{eq:main-cubic}. Throughout the proofs, constants denoted by $C_1,C_2,\ldots$ are local to the proof in which they occur; their relevant dependencies are stated when they are introduced.

\section{Approximate eigenfunctions}
\label{sp:section}

Let $N\geq1$, and let $\mathbb R^N$ carry its Euclidean norm. We write $B_R(x_0)=\{x\in\mathbb R^N:|x-x_0|<R\}$ and $B_R=B_R(0)$. Throughout this section, $A(x)$ is a real symmetric $N\times N$ matrix, $b(x)$ is a vector, and $c(x)$ is a scalar. We assume that $A\in C_b^{1,\gamma}(\mathbb R^N)$ and $b,c\in C_b^\gamma(\mathbb R^N)$ with the exponent $\gamma$ fixed above. The subscript $b$ means that the functions and the indicated derivatives have bounded uniform H\"older norms. For a function $F$ on $\mathbb R^N$, its H\"older seminorm is $[F]_{\gamma;\mathbb R^N}=\sup_{x\ne y}|F(x)-F(y)|/|x-y|^\gamma$. There are constants $a_0,a_1>0$ such that
\begin{equation}\label{sp:ellipticity}
 a_0|\xi|^2\leq \xi\cdot A(x)\xi\leq a_1|\xi|^2
 \quad\text{for }x,\xi\in\mathbb R^N.
\end{equation}
We write
\begin{equation}\label{sp:q}
 q_j(x)=\sum_{i=1}^N\partial_i A_{ij}(x)+b_j(x)
 \quad\text{for }x\in\mathbb R^N,\quad j\in\{1,\ldots,N\}.
\end{equation}
The functions $A,q,c$ are assumed to be Bohr almost periodic. Thus, for every $\eta>0$, the set
\begin{equation}\label{sp:periods}
 \mathcal P_\eta=
 \left\{\tau\in\mathbb R^N:
 \|A(\cdot+\tau)-A\|_\infty+
 \|q(\cdot+\tau)-q\|_\infty+
 \|c(\cdot+\tau)-c\|_\infty<\eta\right\}
\end{equation}
is relatively dense: there is $R_\eta>0$ such that every ball of radius $R_\eta$ contains an element of $\mathcal P_\eta$. To verify relative density, observe that the translates of the triple $(A,q,c)$ form a totally bounded set in the sum of the three supremum norms. For a trigonometric polynomial, this follows from compactness of the finite product of circles containing its coefficient phases. Uniform approximation gives the same property for $(A,q,c)$. Thus there are points $y_1,\ldots,y_m\in\mathbb R^N$ whose translates form an $\eta$-net. Given $x\in\mathbb R^N$, choose $j$ such that the translate by $x$ differs from the translate by $y_j$ by less than $\eta$. Translating the argument by $-y_j$ shows that $x-y_j\in\mathcal P_\eta$. Since $|(x-y_j)-x|\le\max_{1\le j\le m}|y_j|$, the radius $R_\eta=1+\max_{1\le j\le m}|y_j|$ has the required property.

Define
\begin{equation}\label{sp:operators}
 \mathcal L\phi=\operatorname{div}(A\nabla\phi)+b\cdot\nabla\phi+c\phi,
 \qquad
 \mathcal L_p\phi=e^{p\cdot x}\mathcal L(e^{-p\cdot x}\phi)
 \quad\text{for }p\in\mathbb R^N.
\end{equation}
For later calculations, we also set
\begin{equation}\label{sp:cp}
 c_p(x)=p\cdot A(x)p-q(x)\cdot p+c(x),
 \qquad M_p=1+\|c_p\|_\infty.
\end{equation}
Expanding \eqref{sp:operators} gives
\begin{equation}\label{sp:expanded}
 \mathcal L_p\phi
 =\operatorname{tr}(AD^2\phi)+(q-2Ap)\cdot\nabla\phi+c_p\phi.
\end{equation}
If $w\in C^2(\mathbb R^N)$, define
\begin{equation}\label{sp:F}
 F_p[w]=e^{-w}\mathcal L_p(e^w)
 =\operatorname{tr}(AD^2w)+(\nabla w-p)\cdot A(\nabla w-p)
   +q\cdot(\nabla w-p)+c.
\end{equation}
These definitions apply to a bounded potential $c$ of either sign.

\begin{lemma}\label{sp:discounted}
 For every $p\in\mathbb R^N$ and $\delta\in(0,1]$, there is a unique bounded classical solution $w_{\delta,p}$ of
 \begin{equation}\label{sp:discounted-equation}
  \delta w_{\delta,p}=F_p[w_{\delta,p}]
  \quad\text{for }x\in\mathbb R^N.
 \end{equation}
 It satisfies
 \begin{equation}\label{sp:discounted-bounds}
  \|\delta w_{\delta,p}\|_\infty\leq M_p.
 \end{equation}
 For every compact set $P\subset\mathbb R^N$, there is a constant $C_1>0$, depending on $P$ and the coefficient bounds, such that
 \begin{equation}\label{sp:derivative-bounds}
  \|\nabla w_{\delta,p}\|_\infty+
  \|D^2w_{\delta,p}\|_\infty+
  [D^2w_{\delta,p}]_{\gamma;\mathbb R^N}\leq C_1
  \quad\text{for }p\in P,\quad 0<\delta\leq1.
 \end{equation}
\end{lemma}

\begin{proof}
 Fix $p$ and $\delta$, and write
 $\mathcal D_p=\operatorname{tr}(AD^2)+(q-2Ap)\cdot\nabla$.
 For $R>6$, we first solve
 \begin{equation}\label{sp:ball-problem}
  \mathcal D_pU+c_pU-\delta U\log U=0
  \quad\text{for }x\in B_R,
  \qquad U=1\quad\text{for }x\in\partial B_R.
 \end{equation}
 The constants $\ell=\exp(-M_p/\delta)$ and $h=\exp(M_p/\delta)$ satisfy $0<\ell<1<h$. By \eqref{sp:cp}, they are respectively a lower and an upper solution of \eqref{sp:ball-problem}.

 Here is an explicit construction between these constants. Put
 $G(x,s)=c_p(x)s-\delta s\log s$ for $\ell\leq s\leq h$, and choose $K=2M_p+2$ so that $s\mapsto G(x,s)+Ks$ is nondecreasing on $[\ell,h]$, uniformly in $x$. Such a choice follows from
 $|\partial_sG(x,s)|\leq2M_p+1$ on this interval. Starting from $U_0=\ell$, solve successively
 \begin{equation}\label{sp:iteration}
  (K-\mathcal D_p)U_{j+1}=G(x,U_j)+KU_j
  \quad\text{for }x\in B_R,
  \qquad U_{j+1}=1\quad\text{for }x\in\partial B_R.
 \end{equation}
 The maximum principle, applied first to $U_1-\ell$ and then to successive differences, gives
 $\ell\leq U_j\leq U_{j+1}\leq h$. Interior elliptic estimates and monotone convergence therefore yield a solution $U_R$ of \eqref{sp:ball-problem}. Setting $w_R=\log U_R$, we obtain
 \begin{equation}\label{sp:ball-log-bound}
  |\delta w_R(x)|\leq M_p
  \quad\text{for }x\in B_R.
 \end{equation}

 We next derive estimates independent of $R$ and $\delta$ away from the boundary. By \eqref{sp:ball-problem}, $U_R$ solves the linear equation
 \begin{equation}\label{sp:linear-for-U}
  \mathcal D_pU_R+(c_p-\delta w_R)U_R=0
  \quad\text{for }x\in B_R.
 \end{equation}
 We use the local Harnack, Sobolev and Schauder estimates in Gilbarg and Trudinger~\cite{GilbargTrudinger2001}. The zeroth-order coefficient in \eqref{sp:linear-for-U} is bounded uniformly by \eqref{sp:ball-log-bound}. Hence the interior Harnack inequality on concentric balls, followed by the interior $W^{2,r}$ estimate with $r>N$, gives
 \begin{equation}\label{sp:log-gradient}
  \frac{|\nabla U_R(x)|}{U_R(x)}\leq C_2
  \quad\text{for }x\in B_{R-4}.
 \end{equation}
 More explicitly, on any ball $B_4(x_0)\subset B_R$, Harnack's inequality bounds
 $\sup_{B_3(x_0)}U_R$ by a fixed multiple of
 $\inf_{B_3(x_0)}U_R$. The $W^{2,r}$ estimate and Sobolev embedding bound
 $\sup_{B_2(x_0)}|\nabla U_R|$ by a fixed multiple of
 $\sup_{B_3(x_0)}U_R$. Dividing these estimates proves \eqref{sp:log-gradient}. Their constants are uniform for $p$ in a fixed compact set.

 In view of \eqref{sp:log-gradient}, $\delta w_R$ is uniformly Lipschitz on $B_{R-4}$. Applying the interior Schauder estimate to \eqref{sp:linear-for-U}, after division by $U_R(x_0)$ on each unit ball, bounds the normalised second derivatives of $U_R$ in $C^\gamma$. The identities
 \begin{equation}\label{sp:log-hessian}
  \nabla w_R=\frac{\nabla U_R}{U_R},
  \qquad
  D^2w_R=\frac{D^2U_R}{U_R}
          -\frac{\nabla U_R\otimes\nabla U_R}{U_R^2}
 \end{equation}
 then give uniform bounds for $\nabla w_R$ and $D^2w_R$ in $C^\gamma$ on $B_{R-6}$. For fixed $\delta$, \eqref{sp:ball-log-bound} and these estimates allow us to pass to a subsequence as $R\to\infty$. The limit is a bounded solution of \eqref{sp:discounted-equation}, and it satisfies \eqref{sp:discounted-bounds}--\eqref{sp:derivative-bounds}.

 To prove uniqueness, let $w_1,w_2$ be bounded classical solutions and put $z=w_1-w_2$. Each function has bounded gradient by the preceding local argument applied directly on $\mathbb R^N$. Subtracting their equations by means of \eqref{sp:F} gives
 \begin{equation}\label{sp:difference}
  \delta z-\operatorname{tr}(AD^2z)-B(x)\cdot\nabla z=0,
  \qquad B=A(\nabla w_1+\nabla w_2-2p)+q.
 \end{equation}
 The vector field $B$ is bounded. Let $\rho(x)=(1+|x|^2)^{1/2}$. For $\epsilon>0$, the boundedness of $z$ implies that $z-\epsilon\rho$ attains a maximum. At a maximum point, \eqref{sp:difference}, $|\nabla\rho|\leq1$, and $\|D^2\rho\|\leq1$ yield $\delta z\leq C_3\epsilon$. As $\epsilon\downarrow0$, the values of $z$ at these maximum points tend to $\sup z$. Thus $\sup z\leq0$. Applying the same argument to $-z$ proves $z=0$.
\end{proof}

\begin{lemma}\label{sp:oscillation}
 For every $p\in\mathbb R^N$,
 \begin{equation}\label{sp:oscillation-limit}
  \sup_{x\in\mathbb R^N}\delta w_{\delta,p}(x)
  -\inf_{x\in\mathbb R^N}\delta w_{\delta,p}(x)\to0
  \quad\text{as }\delta\downarrow0.
 \end{equation}
\end{lemma}

\begin{proof}
 Fix $p$ and $\eta>0$. For $\tau\in\mathcal P_\eta$, put
 $\widetilde w(x)=w_{\delta,p}(x+\tau)$. By \eqref{sp:periods} and \eqref{sp:derivative-bounds}, substitution into \eqref{sp:F} gives
 \begin{equation}\label{sp:translated-error}
  |\delta\widetilde w-F_p[\widetilde w]|\leq C_4\eta
  \quad\text{for }x\in\mathbb R^N,
 \end{equation}
 where $C_4$ is independent of $\delta$ and $\tau$. Since $F_p$ is unchanged by addition of a constant, the functions
 $\widetilde w-C_4\eta/\delta$ and
 $\widetilde w+C_4\eta/\delta$ are respectively a lower and an upper solution of \eqref{sp:discounted-equation}. The maximum-principle argument in \eqref{sp:difference} therefore implies
 \begin{equation}\label{sp:translated-bound}
  \delta\|w_{\delta,p}(\cdot+\tau)-w_{\delta,p}\|_\infty
  \leq C_4\eta.
 \end{equation}

 For each $x\in\mathbb R^N$, choose $\tau\in\mathcal P_\eta$ with
 $|x+\tau|\leq R_\eta$. Combining \eqref{sp:translated-bound} with
 $\|\nabla w_{\delta,p}\|_\infty\leq C_1$, we find
 \begin{equation}\label{sp:oscillation-estimate}
  |\delta w_{\delta,p}(x)-\delta w_{\delta,p}(0)|
  \leq C_4\eta+\delta C_1R_\eta.
 \end{equation}
 First let $\delta\downarrow0$ in \eqref{sp:oscillation-estimate}, and then let $\eta\downarrow0$. This proves \eqref{sp:oscillation-limit}.
\end{proof}

We use positive test functions whose logarithms grow sublinearly. More precisely, define
\begin{equation}\label{sp:admissible}
 \mathcal A=\left\{\phi\in C^2(\mathbb R^N):
 \phi>0,\quad\|\nabla\log\phi\|_\infty<\infty,\quad
 \lim_{|x|\to\infty}\frac{|\log\phi(x)|}{|x|}=0\right\}.
\end{equation}
For $p\in\mathbb R^N$, let
\begin{align}
 \underline k(p)&=\sup\{\lambda\in\mathbb R:
   \mathcal L_p\phi\geq\lambda\phi
   \text{ in }\mathbb R^N\text{ for some }\phi\in\mathcal A\},\label{sp:lower}\\
 \overline k(p)&=\inf\{\lambda\in\mathbb R:
   \mathcal L_p\phi\leq\lambda\phi
   \text{ in }\mathbb R^N\text{ for some }\phi\in\mathcal A\}.
 \label{sp:upper}
\end{align}

\begin{lemma}\label{sp:ordering}
 The quantities in \eqref{sp:lower}--\eqref{sp:upper} are finite and satisfy
 $\underline k(p)\leq\overline k(p)$ for every $p\in\mathbb R^N$.
\end{lemma}

\begin{proof}
 Suppose that $\phi,\psi\in\mathcal A$ satisfy
 $\mathcal L_p\phi\geq\lambda\phi$ and
 $\mathcal L_p\psi\leq\nu\psi$. Set $h=\log\phi-\log\psi$.
 By \eqref{sp:F},
 \begin{equation}\label{sp:log-comparison}
  \lambda-\nu\leq\operatorname{tr}(AD^2h)+B(x)\cdot\nabla h,
  \qquad B=A(\nabla\log\phi+\nabla\log\psi-2p)+q.
 \end{equation}
 The vector field $B$ is bounded by \eqref{sp:admissible}. Moreover,
 $h(x)=o(|x|)$, so $h-\epsilon\rho$ attains a global maximum for each
 $\epsilon>0$, where $\rho(x)=(1+|x|^2)^{1/2}$.
 Evaluating \eqref{sp:log-comparison} at this point gives
 $\lambda-\nu\leq C_5\epsilon$. Letting $\epsilon\downarrow0$ proves
 $\lambda\leq\nu$, and taking the supremum and infimum proves the asserted ordering. The constant test function in \eqref{sp:expanded} also gives
 $\underline k(p)\geq\inf c_p$ and $\overline k(p)\leq\sup c_p$.
 These bounds and the ordering prove finiteness.
\end{proof}

\begin{proposition}\label{sp:effective}
 For every $p\in\mathbb R^N$, the two generalised eigenvalues coincide. Writing their common value as $k(p)$, we have
 \begin{equation}\label{sp:uniform-cell-limit}
  \|\delta w_{\delta,p}-k(p)\|_\infty\to0
  \quad\text{as }\delta\downarrow0.
 \end{equation}
 The function $k$ is convex and continuous. It also satisfies
 \begin{equation}\label{sp:quadratic-bounds}
  a_0|p|^2-\|q\|_\infty|p|+\inf c
  \leq k(p)\leq
  a_1|p|^2+\|q\|_\infty|p|+\sup c
  \quad\text{for }p\in\mathbb R^N.
 \end{equation}
\end{proposition}

\begin{proof}
 Since $w_{\delta,p}$ is bounded and has bounded gradient, the function
 $\exp(w_{\delta,p})$ belongs to $\mathcal A$. By
 \eqref{sp:discounted-equation} and Lemma~\ref{sp:ordering},
 \begin{equation}\label{sp:squeeze}
  \inf\delta w_{\delta,p}\leq\underline k(p)
  \leq\overline k(p)\leq\sup\delta w_{\delta,p}.
 \end{equation}
 Lemma~\ref{sp:oscillation} now proves both equality and
 \eqref{sp:uniform-cell-limit}. The constant test function and
 \eqref{sp:ellipticity} give \eqref{sp:quadratic-bounds}.

 To prove convexity, fix $p,r\in\mathbb R^N$, $\theta\in(0,1)$ and
 $\epsilon>0$. By \eqref{sp:uniform-cell-limit}, choose bounded functions
 $w_p,w_r$ with bounded gradients such that
 $F_p[w_p]\leq k(p)+\epsilon$ and
 $F_r[w_r]\leq k(r)+\epsilon$. Set
 $s=\theta p+(1-\theta)r$ and $w=\theta w_p+(1-\theta)w_r$.
 Expanding the quadratic term in \eqref{sp:F} gives the exact identity
 \begin{align}
 F_s[w]={}&\theta F_p[w_p]+(1-\theta)F_r[w_r]\notag\\
 &-\theta(1-\theta)
 [\nabla w_p-p-\nabla w_r+r]\cdot A
 [\nabla w_p-p-\nabla w_r+r].\label{sp:convexity-identity}
 \end{align}
 In view of \eqref{sp:ellipticity}, the last term is nonpositive. Using
 $e^w$ in \eqref{sp:upper} therefore yields
 $k(s)\leq\theta k(p)+(1-\theta)k(r)+\epsilon$.
 Letting $\epsilon\downarrow0$ proves convexity. A finite convex function on
 $\mathbb R^N$ is locally Lipschitz, so \eqref{sp:quadratic-bounds} also gives
 continuity.
\end{proof}

\begin{lemma}\label{sp:coefficient-continuity}
 Let $(A_j,q_j,c_j)$ be coefficient triples satisfying the assumptions of this section, with common ellipticity constants, and suppose that
 \begin{equation}\label{sp:coefficient-convergence}
  \|A_j-A\|_\infty+\|q_j-q\|_\infty+\|c_j-c\|_\infty\to0
  \quad\text{as }j\to\infty.
 \end{equation}
 If $k_j$ is the corresponding generalised eigenvalue, then $k_j\to k$ locally uniformly on $\mathbb R^N$.
\end{lemma}

\begin{proof}
 Fix $p\in\mathbb R^N$ and $\epsilon>0$. By
 \eqref{sp:uniform-cell-limit}, choose $\delta>0$ such that
 $\|F_p[w_{\delta,p}]-k(p)\|_\infty<\epsilon$.
 The first and second derivatives of this fixed function are bounded by
 Lemma~\ref{sp:discounted}. Thus \eqref{sp:coefficient-convergence} and
 \eqref{sp:F} imply
 $\|F_{j,p}[w_{\delta,p}]-F_p[w_{\delta,p}]\|_\infty<\epsilon$
 for all sufficiently large $j$. Inserting $e^{w_{\delta,p}}$ in the two
 definitions of $k_j(p)$ gives $|k_j(p)-k(p)|\leq2\epsilon$.
 Hence $k_j(p)\to k(p)$ for each $p$.

 The bounds \eqref{sp:quadratic-bounds} are uniform in $j$ on bounded sets,
 because \eqref{sp:coefficient-convergence} bounds the coefficients uniformly.
 Convexity then gives a common Lipschitz bound on each closed ball from the
 common bound on a slightly larger ball. A finite covering by small balls,
 together with pointwise convergence at their centres, proves local uniform
 convergence.
\end{proof}

\subsection{The convex set determined by the eigenvalue}
\label{sp:convex-subsection}

In this subsection assume $\inf c>0$. Define the Legendre transform and its
zero sublevel set by
\begin{equation}\label{sp:I-W}
 I(v)=\sup_{p\in\mathbb R^N}\{p\cdot v-k(p)\},
 \qquad {W}=\{v\in\mathbb R^N:I(v)\leq0\}.
\end{equation}
For $p\in\mathbb R^N$, the subdifferential of $k$ is
\begin{equation}\label{sp:subdifferential}
 \partial k(p)=\{v\in\mathbb R^N:
 k(r)\geq k(p)+v\cdot(r-p)\text{ for every }r\in\mathbb R^N\}.
\end{equation}
Let $\mathbb S^{N-1}=\{e\in\mathbb R^N:|e|=1\}$. For $e\in\mathbb S^{N-1}$, define
\begin{equation}\label{sp:support}
 h_W(e)=\max_{v\in{W}}e\cdot v.
\end{equation}
The support function in \eqref{sp:support} records an extremal projection of
${W}$. Its values may have either sign.

\begin{lemma}\label{sp:convex-body}
 The function $I$ is finite, convex, continuous and coercive. The set
 ${W}$ is a compact convex set with nonempty interior, and
 \begin{equation}\label{sp:interior}
  \operatorname{int}{W}=\{I<0\},
  \qquad {W}=\overline{\{I<0\}},
  \qquad \min_{v\in\mathbb R^N}I(v)=-k(0)<0.
 \end{equation}
 Moreover,
 \begin{equation}\label{sp:support-formula}
  h_W(e)=\min_{\lambda>0}\frac{k(\lambda e)}{\lambda}
  \quad\text{for }e\in\mathbb S^{N-1},
 \end{equation}
 and $h_W(e)+h_W(-e)>0$ for every $e\in\mathbb S^{N-1}$.
\end{lemma}

\begin{proof}
 The lower quadratic bound in \eqref{sp:quadratic-bounds} makes the supremum
 in \eqref{sp:I-W} finite and attained for each $v$. The upper quadratic bound
 gives
 \begin{equation}\label{sp:I-coercive}
  I(v)\geq\frac{((|v|-\|q\|_\infty)_+)^2}{4a_1}-\sup c
  \quad\text{for }v\in\mathbb R^N,
 \end{equation}
 where $r_+=\max\{r,0\}$ for $r\in\mathbb R$.
 By its definition, $I$ is convex; finiteness implies continuity, and
 \eqref{sp:I-coercive} implies coercivity. Since $k$ is finite and convex,
 its subdifferential at zero is nonempty. If $v_0\in\partial k(0)$, the
 defining subgradient inequality gives
 $I(v_0)=-k(0)$. Conversely, the choice $p=0$ in \eqref{sp:I-W} gives
 $I(v)\geq-k(0)$ for every $v$. By \eqref{sp:quadratic-bounds},
 $k(0)\geq\inf c>0$, proving the last assertion of \eqref{sp:interior}.

 It follows that ${W}$ is compact and convex and contains a ball
 about $v_0$. To verify the first assertion of \eqref{sp:interior}, suppose
 that $I(v)=0$ and $v$ lies in the interior of ${W}$. Extend the
 segment from $v_0$ through $v$ a short distance to a point $z\in{W}$.
 Convexity on this segment then gives $I(v)<0$, a contradiction. Finally,
 for $v\in{W}$ and $0<\theta<1$, convexity gives
 $I((1-\theta)v+\theta v_0)<0$. Letting $\theta\downarrow0$ proves the
 closure assertion.

 For $\lambda>0$ and $v\in{W}$, \eqref{sp:I-W} gives
 $\lambda e\cdot v\leq k(\lambda e)$. Hence the left-hand side of
 \eqref{sp:support-formula} is at most the right-hand side. The quotient
 tends to $+\infty$ both as $\lambda\downarrow0$ and as
 $\lambda\to\infty$, by $k(0)>0$ and \eqref{sp:quadratic-bounds}.
 Choose a minimiser $\lambda_e>0$ and put
 $a=k(\lambda_e e)/\lambda_e$. The convex function
 $\lambda\mapsto k(\lambda e)-a\lambda$ has a minimum at $\lambda_e$.
 The subgradient chain rule therefore supplies
 $v_e\in\partial k(\lambda_e e)$ with $e\cdot v_e=a$.
 Fenchel equality yields
 $I(v_e)=\lambda_e e\cdot v_e-k(\lambda_e e)=0$.
 Thus $v_e\in{W}$ and equality holds in
 \eqref{sp:support-formula}. The sum $h_W(e)+h_W(-e)$ is the width of
 ${W}$ in direction $e$; it is positive because ${W}$ contains
 a ball.
\end{proof}

\section{Propagation from compactly supported data}
\label{log:section}

\subsection{Comparison along straight lines}

Fix $T_0\in(0,\infty]$. In this subsection, $k$ and $I$ are the convex functions in \eqref{eq:k-definition}--\eqref{eq:I-W}. We use upper semicontinuous viscosity subsolutions, tested by smooth functions touching from above at interior points.

\begin{lemma}\label{ctl:restriction}
Let $a\in\mathbb R$ and $v\in\mathbb R^N$. Suppose that $z:(0,T_0)\times\mathbb R^N\to[0,\infty)$ is upper semicontinuous, locally bounded, and a viscosity subsolution of
\begin{equation}\label{ctl:transport}
 \min\{z,z_t+v\cdot Dz-a\}\le0
 \quad\text{in }(0,T_0)\times\mathbb R^N.
\end{equation}
For $s\in(0,T_0)$ and $y\in\mathbb R^N$, define
\begin{equation}\label{ctl:line}
 m(\tau)=z(\tau,y+(\tau-s)v)
 \quad\text{for }\tau\in(0,T_0).
\end{equation}
Then $m$ is a viscosity subsolution of $\min\{m,m'-a\}\le0$ on $(0,T_0)$.
\end{lemma}

\begin{proof}
The function $m$ is upper semicontinuous and locally bounded by \eqref{ctl:line}. Let $\tau_0\in(0,T_0)$, and let $\psi$ touch $m$ from above at $\tau_0$. When $m(\tau_0)=0$, the asserted viscosity inequality follows immediately. We therefore suppose that $m(\tau_0)>0$. Adding $(\tau-\tau_0)^4$ to $\psi$, and subtracting a constant if necessary, makes this contact strict with $m(\tau_0)-\psi(\tau_0)=0$ while preserving $\psi'(\tau_0)$.

Choose $r>0$ such that $[\tau_0-r,\tau_0+r]\subset(0,T_0)$ and the contact is strict on this interval. For each positive integer $j$, maximise
\begin{equation}\label{ctl:penalisation}
 z(\tau,x)-\psi(\tau)-j|x-y-(\tau-s)v|^2
\end{equation}
over the compact set given by $|\tau-\tau_0|\le r$ and $|x-y-(\tau-s)v|\le r$. Upper semicontinuity gives a maximiser $(\tau_j,x_j)$. Since the value at $(\tau_0,y+(\tau_0-s)v)$ is zero and $z$ is bounded above on this set, \eqref{ctl:penalisation} yields
\[
 |x_j-y-(\tau_j-s)v|\to0
 \quad\text{as }j\to\infty.
\]
For any subsequential limit $\widehat\tau$ of $\tau_j$, upper semicontinuity and the nonnegative maximal value give $m(\widehat\tau)-\psi(\widehat\tau)\ge0$. The strict contact therefore implies $\widehat\tau=\tau_0$. It also follows that
\[
 z(\tau_j,x_j)\to m(\tau_0)>0
 \quad\text{as }j\to\infty.
\]
Consequently the maximisers lie in the interior for all sufficiently large $j$.

At such a maximiser, the test function in \eqref{ctl:penalisation}, after adding its contact constant, satisfies
\[
 \partial_\tau\bigl(\psi(\tau)+j|x-y-(\tau-s)v|^2\bigr)
 +v\cdot D_x\bigl(\psi(\tau)+j|x-y-(\tau-s)v|^2\bigr)
 =\psi'(\tau).
\]
By \eqref{ctl:transport}, we obtain $\psi'(\tau_j)\le a$. Passing to the limit proves $\psi'(\tau_0)\le a$, as required.
\end{proof}

\begin{lemma}\label{ctl:scalar}
Suppose that $m:(0,T_0)\to[0,\infty)$ is upper semicontinuous, locally bounded, and a viscosity subsolution of $\min\{m,m'-a\}\le0$, where $a\in\mathbb R$. Then
\begin{equation}\label{ctl:scalar-bound}
 m(t)\le\max\{0,m(s)+a(t-s)\}
 \quad\text{for }0<s<t<T_0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $0<s<t<S<T_0$ and positive numbers $\delta,\eta$. If $a\ge0$, set
\[
 Y(\tau)=m(s)+\delta+(a+\eta)(\tau-s)
 \quad\text{for }\tau\in[s,S).
\]
If $a<0$, define $\rho_\delta(r)=(r+\sqrt{r^2+\delta^2})/2$ and set
\[
 Y(\tau)=\rho_\delta\bigl(m(s)+a(\tau-s)\bigr)
          +\delta+\eta(\tau-s)
 \quad\text{for }\tau\in[s,S).
\]
In either case, $Y(s)>m(s)$, $Y>0$, and $Y'\ge a+\eta$. For the second formula, the derivative bound follows from $0<\rho_\delta'<1$ and $a<0$.

Suppose that $m(t)>Y(t)$. Choose $\kappa>0$ sufficiently small that
\[
 m(t)-Y(t)-\frac{\kappa}{S-t}>0.
\]
Since $m$ is bounded above on $[s,S]$, the upper semicontinuous function $m(\tau)-Y(\tau)-\kappa/(S-\tau)$ attains a positive maximum at a point $\tau_*\in(s,S)$. Its test function touches $m$ at a positive value and has derivative
\[
 Y'(\tau_*)+\frac{\kappa}{(S-\tau_*)^2}>a.
\]
This contradicts the viscosity inequality for $m$. Hence $m(t)\le Y(t)$. Letting $\eta\downarrow0$ and then $\delta\downarrow0$ gives \eqref{ctl:scalar-bound}, because $\rho_\delta(r)\to\max\{0,r\}$.
\end{proof}

\begin{lemma}\label{ctl:straight-line}
Suppose that $z:(0,T_0)\times\mathbb R^N\to[0,\infty)$ is upper semicontinuous, locally bounded, and a viscosity subsolution of
\begin{equation}\label{ctl:obstacle}
 \min\{z,z_t+k(Dz)\}\le0
 \quad\text{in }(0,T_0)\times\mathbb R^N.
\end{equation}
Then
\begin{equation}\label{ctl:action-bound}
 z(t,x)\le
 \max\left\{0,z(s,y)+(t-s)I\left(\frac{x-y}{t-s}\right)\right\}
 \quad\text{for }0<s<t<T_0\text{ and }x,y\in\mathbb R^N.
\end{equation}
\end{lemma}

\begin{proof}
Fix $v\in\mathbb R^N$. By \eqref{eq:I-W}, $p\cdot v-I(v)\le k(p)$ for every $p\in\mathbb R^N$. At each positive contact point in \eqref{ctl:obstacle}, this inequality gives $z_t+v\cdot Dz-I(v)\le0$ in the viscosity sense. Thus $z$ satisfies \eqref{ctl:transport} with $a=I(v)$. Applying Lemmas~\ref{ctl:restriction} and~\ref{ctl:scalar} along \eqref{ctl:line}, and choosing $v=(x-y)/(t-s)$, proves \eqref{ctl:action-bound}.
\end{proof}

\begin{lemma}\label{ctl:point-source}
Under the hypotheses of Lemma~\ref{ctl:straight-line}, suppose that constants $C_1>0$ and $s_0\in(0,T_0)$ satisfy
\begin{equation}\label{ctl:source-bound}
 z(s,0)\le C_1s
 \quad\text{for }0<s<s_0.
\end{equation}
Then
\begin{equation}\label{ctl:source-conclusion}
 z(t,x)\le\max\{0,tI(x/t)\}
 \quad\text{for }0<t<T_0\text{ and }x\in\mathbb R^N.
\end{equation}
\end{lemma}

\begin{proof}
For $0<s<\min\{s_0,t\}$, Lemma~\ref{ctl:straight-line} and \eqref{ctl:source-bound} yield
\[
 z(t,x)\le\max\left\{0,C_1s+(t-s)I\left(\frac{x}{t-s}\right)\right\}.
\]
Since $I$ is continuous, letting $s\downarrow0$ proves \eqref{ctl:source-conclusion}.
\end{proof}

\subsection{Logarithmic rescaling}

We use the coefficients and operators defined in
\eqref{sp:operators}--\eqref{sp:F}, and assume $c(x)\ge c_0>0$.
Let $f:\mathbb R^N\times[0,1]\to\mathbb R$ be uniformly
H\"older continuous in $x$ and uniformly $C^{1,\alpha}$ in its
second variable.  The reaction assumptions are
\begin{equation}\label{log:reaction}
 \begin{gathered}
 f(x,0)=f(x,1)=0,
 \qquad \inf_{x\in\mathbb R^N}f(x,s)>0
 \text{ for }0<s<1,\\
 f_u(x,0)=c(x),\qquad f(x,s)\le c(x)s
 \text{ for }x\in\mathbb R^N\text{ and }0\le s\le1.
 \end{gathered}
\end{equation}
In particular, there is a constant $C_1>0$ such that
\begin{equation}\label{log:linearisation-error}
 \left|\frac{f(x,s)}s-c(x)\right|\le C_1s^\alpha
 \text{ for }x\in\mathbb R^N\text{ and }0<s\le1.
\end{equation}
Write $\mathcal D=\mathcal L-c$, and let $P_t$ be its transition
semigroup.  For a nonzero function $u_0\in C_c(\mathbb R^N)$
with $0\le u_0\le1$, we consider
\begin{equation}\label{log:cauchy-problem}
 \begin{cases}
 u_t=\mathcal Du+f(x,u)
   &\text{for }t>0\text{ and }x\in\mathbb R^N,\\
 u(0,x)=u_0(x)&\text{for }x\in\mathbb R^N.
 \end{cases}
\end{equation}
The constants in this section may depend on $u_0$ and the coefficient
bounds.  Their independence of a small parameter is stated where it
is needed.

\begin{lemma}\label{log:solution}
Problem \eqref{log:cauchy-problem} has a unique global bounded
solution, classical for positive times, and
\begin{equation}\label{log:solution-bounds}
 0<u(t,x)\le1
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
There exist $x_*\in\mathbb R^N$ and constants
$C_2,C_3>0$ such that
\begin{equation}\label{log:gaussian-lower}
 u(T,X)\ge C_2T^{-N/2}
 \exp\left(-C_3T-C_3\frac{|X-x_*|^2+1}{T}\right)
 \text{ for }T\ge1\text{ and }X\in\mathbb R^N.
\end{equation}
\end{lemma}

\begin{proof}
Extend $f$ from $[0,1]$ to a uniformly Lipschitz function of its
second variable.  The integral equation
\begin{equation}\label{log:mild-equation}
 u(t,\cdot)=P_tu_0+
 \int_0^tP_{t-s}\bigl[f(\cdot,u(s,\cdot))\bigr]\,ds
 \text{ for }t\ge0
\end{equation}
is a contraction on a sufficiently short time interval in the
space of bounded uniformly continuous functions; see Friedman~\cite{Friedman1964} or Evans~\cite{Evans2010} for the underlying linear parabolic theory.  By
\eqref{log:reaction}, the constants $0$ and $1$ are solutions.
Parabolic comparison therefore keeps the solution of
\eqref{log:mild-equation} between these constants.  The same
contraction argument can consequently be continued for all times.
It also gives uniqueness, while interior parabolic regularity
makes the solution classical for $t>0$.

Let $G(T,X,Y)$ be the positive fundamental solution of $\mathcal D$,
so $P_Tg(X)=\int_{\mathbb R^N}G(T,X,Y)g(Y)\,dY$.
The Gaussian lower estimate for uniformly elliptic operators with
bounded coefficients gives constants $C_4,C_5>0$ such that
\begin{equation}\label{log:kernel-lower}
 G(T,X,Y)\ge C_4T^{-N/2}
 \exp\left(-C_5T-C_5\frac{|X-Y|^2}{T}\right)
 \text{ for }T\ge1\text{ and }X,Y\in\mathbb R^N.
\end{equation}
We use the fundamental-solution estimates of
Aronson~\cite{Aronson1967,Aronson1968}; the bounded first-order
coefficient permits the factor $e^{-C_5T}$ in
\eqref{log:kernel-lower}.  The corresponding local estimate also
makes $G$ positive for every $T>0$.

Since $u_0$ is continuous and nonzero, there exist
$x_*\in\mathbb R^N$, $r_*>0$, and $m_*>0$ such that
$u_0\ge m_*$ on $B_{r_*}(x_*)$.
By \eqref{log:reaction} and parabolic comparison,
$u(T,X)\ge P_Tu_0(X)>0$.
Integrating \eqref{log:kernel-lower} over $B_{r_*}(x_*)$ and using
$|X-Y|^2\le2|X-x_*|^2+2r_*^2$ proves
\eqref{log:gaussian-lower}.  This also completes
\eqref{log:solution-bounds}.
\end{proof}

For $\epsilon>0$, define
\begin{equation}\label{log:scaling}
 u^\epsilon(t,x)=u(t/\epsilon,x/\epsilon),
 \qquad
 v^\epsilon(t,x)=-\epsilon\log u^\epsilon(t,x)
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
By \eqref{log:solution-bounds}, these functions are well defined and
$v^\epsilon\ge0$.

\begin{lemma}\label{log:local-bound}
The family $v^\epsilon$, for $0<\epsilon\le1$, is uniformly
bounded above on each compact subset of
$(0,\infty)\times\mathbb R^N$ as $\epsilon\to0$.
Moreover,
\begin{equation}\label{log:limsup-gaussian}
 \limsup_{\substack{\epsilon\to0\\(s,y)\to(t,x)}}
 v^\epsilon(s,y)
 \le C_6t+C_6\frac{|x|^2}{t}
 \text{ for }t>0\text{ and }x\in\mathbb R^N,
\end{equation}
where $C_6$ is independent of $t$ and $x$.
\end{lemma}

\begin{proof}
Take $T=t/\epsilon$ and $X=x/\epsilon$ in
\eqref{log:gaussian-lower}.  For $t\ge\epsilon$, taking
$-\epsilon$ times the logarithm gives
\begin{equation}\label{log:scaled-gaussian}
 v^\epsilon(t,x)
 \le C_3t+C_3\frac{|x-\epsilon x_*|^2+\epsilon^2}{t}
       +\frac{N\epsilon}{2}\log\frac{t}{\epsilon}
       -\epsilon\log C_2.
\end{equation}
On a compact set with $t>0$, the last two terms tend uniformly to
zero, and the other terms remain bounded.  Passing to the upper
limit in \eqref{log:scaled-gaussian} proves
\eqref{log:limsup-gaussian}, after increasing the constant if
necessary.
\end{proof}

We now define the upper and lower half-relaxed limits by
\begin{align}
 \overline v(t,x)
 &=\limsup_{\substack{\epsilon\to0\\(s,y)\to(t,x)}}
       v^\epsilon(s,y),\label{log:upper-limit}\\
 \underline v(t,x)
 &=\liminf_{\substack{\epsilon\to0\\(s,y)\to(t,x)}}
       v^\epsilon(s,y).
       \label{log:lower-limit}
\end{align}
By Lemma~\ref{log:local-bound}, both functions are finite and
$0\le\underline v\le\overline v$.
The function $\overline v$ is upper semicontinuous, and
\eqref{log:limsup-gaussian} gives
\begin{equation}\label{log:point-source-bound}
 \overline v(s,0)\le C_6s
 \text{ for }s>0.
\end{equation}
Let $k$ be the effective eigenvalue in
Proposition~\ref{sp:effective}, and set
\begin{equation}\label{log:rate-and-limit}
 I(v)=\sup_{p\in\mathbb R^N}\{p\cdot v-k(p)\},
 \qquad
 V(t,x)=\max\{0,tI(x/t)\}
 \text{ for }v,x\in\mathbb R^N\text{ and }t>0.
\end{equation}
The quadratic bounds in \eqref{sp:quadratic-bounds} show that
$I$ is finite everywhere.  It is convex, hence continuous.
In particular, $V$ is continuous on
$(0,\infty)\times\mathbb R^N$.

\begin{lemma}\label{log:exponential-comparison}
For every $p\in\mathbb R^N$ and $\eta>0$, there is a constant
$C_7=C_7(p,\eta)>0$ such that
\begin{equation}\label{log:exponential-bound}
 u(T,X)\le C_7\exp\bigl((k(p)+\eta)T-p\cdot X\bigr)
 \text{ for }T\ge0\text{ and }X\in\mathbb R^N.
\end{equation}
Consequently,
\begin{equation}\label{log:lower-limit-bound}
 \underline v(t,x)\ge V(t,x)
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
There also exist constants $C_8,C_9>0$ such that
\begin{equation}\label{log:global-exterior-bound}
 u(T,X)\le C_8\exp\left(C_9T-\frac{|X|}{\sqrt N}\right)
 \text{ for }T\ge0\text{ and }X\in\mathbb R^N.
\end{equation}
\end{lemma}

\begin{proof}
Fix $p$ and $\eta$.
By \eqref{sp:uniform-cell-limit}, choose $\delta>0$ such that
$\|\delta w_{\delta,p}-k(p)\|_\infty\le\eta$.
For $\Phi(X)=\exp(-p\cdot X+w_{\delta,p}(X))$,
\eqref{sp:discounted-equation} gives
\begin{equation}\label{log:Phi-inequality}
 \mathcal L\Phi\le(k(p)+\eta)\Phi
 \text{ for }X\in\mathbb R^N.
\end{equation}
Compact support of $u_0$ and positivity of $\Phi$ allow a constant
$C_{10}>0$ such that $u_0\le C_{10}\Phi$ on $\mathbb R^N$.
By \eqref{log:reaction}, $u_T\le\mathcal Lu$.
Linear parabolic comparison with
$C_{10}e^{(k(p)+\eta)T}\Phi$ therefore gives
\begin{equation}\label{log:corrected-exponential-bound}
 u(T,X)\le C_{10}
 e^{(k(p)+\eta)T-p\cdot X+w_{\delta,p}(X)}
 \text{ for }T\ge0\text{ and }X\in\mathbb R^N.
\end{equation}
The comparison applies on the whole space because the positive part
of the difference is bounded; it also follows by adding a growing
quadratic supersolution, comparing on balls, and then removing that
supersolution.  Since $w_{\delta,p}$ is bounded,
\eqref{log:corrected-exponential-bound} implies
\eqref{log:exponential-bound}.

Substituting the scaling \eqref{log:scaling} into
\eqref{log:exponential-bound} gives
\[
 v^\epsilon(t,x)
 \ge p\cdot x-(k(p)+\eta)t-\epsilon\log C_7.
\]
Taking the lower half-relaxed limit, and then letting $\eta\downarrow0$,
yields $\underline v(t,x)\ge p\cdot x-tk(p)$.
This inequality holds for every $p$.  Taking the supremum in $p$
and using $\underline v\ge0$ proves
\eqref{log:lower-limit-bound}.

Finally, use \eqref{log:exponential-bound} with $\eta=1$ and
$p\in\{\pm e_1,\ldots,\pm e_N\}$.
Taking the largest of the finitely many prefactors and growth
constants, and choosing a coordinate with
$|X_i|\ge|X|/\sqrt N$, gives
\eqref{log:global-exterior-bound}.
\end{proof}

For the next calculation, define
\begin{equation}\label{log:microscopic-Hamiltonian}
 H(y,p)=p\cdot A(y)p-q(y)\cdot p+c(y)
 \text{ for }y,p\in\mathbb R^N.
\end{equation}
Direct differentiation in \eqref{log:scaling} gives
\begin{equation}\label{log:scaled-equation}
 v_t^\epsilon
 -\epsilon\operatorname{tr}\bigl(A(x/\epsilon)D^2v^\epsilon\bigr)
 +H(x/\epsilon,Dv^\epsilon)
 +\frac{f(x/\epsilon,u^\epsilon)}{u^\epsilon}
 -c(x/\epsilon)=0
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
We use the viscosity definition for semicontinuous functions:
a smooth function touching from above at an interior point supplies
the subsolution inequality there; see
Crandall, Ishii and Lions~\cite{CIL1992}.

\begin{lemma}\label{log:obstacle-subsolution}
The function $\overline v$ is a viscosity subsolution of
\begin{equation}\label{log:effective-obstacle}
 \min\{\overline v,\overline v_t+k(D\overline v)\}\le0
 \text{ in }(0,\infty)\times\mathbb R^N.
\end{equation}
\end{lemma}

\begin{proof}
Let a smooth function $\varphi$ touch $\overline v$ from above at
$(t_0,x_0)$, where $t_0>0$.
If $\overline v(t_0,x_0)=0$, the inequality in
\eqref{log:effective-obstacle} follows from its first entry.
Suppose therefore that $\overline v(t_0,x_0)>0$, and set
$p=D\varphi(t_0,x_0)$.
By adding a function that vanishes to first order at $(t_0,x_0)$,
we may make the contact strict on a compact neighbourhood contained
in $(0,\infty)\times\mathbb R^N$.
Fix $\delta\in(0,1]$ and use the perturbed test function
\begin{equation}\label{log:perturbed-test}
 \varphi^\epsilon(t,x)
 =\varphi(t,x)-\epsilon w_{\delta,p}(x/\epsilon).
\end{equation}
For fixed $\delta$, boundedness of $w_{\delta,p}$ implies
$\varphi^\epsilon\to\varphi$ uniformly.
By \eqref{log:upper-limit} and the strict contact, there are
$\epsilon_j\to0$ and interior maximum points $(t_j,x_j)$ of
$v^{\epsilon_j}-\varphi^{\epsilon_j}$ such that
\begin{equation}\label{log:contact-sequence}
 (t_j,x_j)\to(t_0,x_0),
 \qquad
 v^{\epsilon_j}(t_j,x_j)\to\overline v(t_0,x_0)>0.
\end{equation}
For completeness, one obtains these points by first choosing a
sequence that attains the upper half-relaxed limit and then
maximising on the compact neighbourhood.  Uniform convergence of
the perturbed tests and strictness of the contact force each limit
of the maximisers to be $(t_0,x_0)$.

Put $y_j=x_j/\epsilon_j$ and $r_j=D\varphi(t_j,x_j)$.
At the maximum point in \eqref{log:contact-sequence}, the equation
\eqref{log:scaled-equation} yields
\begin{align}
 0\ge{}&\varphi_t(t_j,x_j)
 -\epsilon_j\operatorname{tr}
       \bigl(A(y_j)D^2\varphi(t_j,x_j)\bigr)
 +F_{r_j}[w_{\delta,p}](y_j)\notag\\
 &+\frac{f(y_j,u^{\epsilon_j}(t_j,x_j))}
            {u^{\epsilon_j}(t_j,x_j)}-c(y_j).
 \label{log:contact-inequality}
\end{align}
Here the sign of the corrector in \eqref{log:perturbed-test}
produces $+\operatorname{tr}(AD^2w_{\delta,p})$ after insertion
into the second-order term.  Together with
\eqref{log:microscopic-Hamiltonian}, this is precisely the
expression $F_{r_j}[w_{\delta,p}]$ in \eqref{sp:F}.

By \eqref{log:contact-sequence}, there exists $a>0$ such that
$u^{\epsilon_j}(t_j,x_j)\le e^{-a/\epsilon_j}$ for
sufficiently large $j$.
It follows from \eqref{log:linearisation-error} that the last line
of \eqref{log:contact-inequality} tends to zero.
Moreover, $r_j\to p$, and the uniform gradient bound in
\eqref{sp:derivative-bounds} gives
\[
 F_{r_j}[w_{\delta,p}](y_j)
 =F_p[w_{\delta,p}](y_j)+o(1)
 =\delta w_{\delta,p}(y_j)+o(1)
 \text{ as }j\to\infty.
\]
The second equality follows from
\eqref{sp:discounted-equation}.
The term multiplied by $\epsilon_j$ in
\eqref{log:contact-inequality} also tends to zero.
Consequently,
\[
 \varphi_t(t_0,x_0)+k(p)
 \le\|\delta w_{\delta,p}-k(p)\|_\infty.
\]
Letting $\delta\downarrow0$ and using
\eqref{sp:uniform-cell-limit} proves
$\varphi_t(t_0,x_0)+k(D\varphi(t_0,x_0))\le0$.
This is the required inequality at every positive contact point,
and proves \eqref{log:effective-obstacle}.
\end{proof}

\begin{proposition}\label{log:convergence}
For the solution of \eqref{log:cauchy-problem},
\begin{equation}\label{log:uniform-limit}
 -\epsilon\log u(t/\epsilon,x/\epsilon)
 \to\max\{0,tI(x/t)\}
 \text{ locally uniformly for }t>0\text{ and }x\in\mathbb R^N
 \text{ as }\epsilon\to0.
\end{equation}
\end{proposition}

\begin{proof}
Apply Lemma~\ref{ctl:point-source} with
$z=\overline v$.
The required convexity and continuity of $k$ follow from
Proposition~\ref{sp:effective}; finiteness of its Legendre transform
was verified after \eqref{log:rate-and-limit}.
The obstacle inequality is Lemma~\ref{log:obstacle-subsolution},
and the bound at the origin is
\eqref{log:point-source-bound}.
We conclude that $\overline v(t,x)\le V(t,x)$.
On the other hand, Lemma~\ref{log:exponential-comparison} gives
$\underline v(t,x)\ge V(t,x)$.
Since $\underline v\le\overline v$, both half-relaxed limits
therefore equal the continuous function $V$.

To obtain local uniform convergence, suppose that it fails on a
compact subset of $(0,\infty)\times\mathbb R^N$.
There would then be a sequence $\epsilon_j\to0$ and points
$(t_j,x_j)$ in that compact set where
$|v^{\epsilon_j}(t_j,x_j)-V(t_j,x_j)|$ has a fixed positive
lower bound.  After passage to a subsequence,
$(t_j,x_j)$ converges to a point $(t,x)$ in the same compact set.
The definitions \eqref{log:upper-limit}--\eqref{log:lower-limit}
and continuity of $V$ contradict this lower bound.
This proves \eqref{log:uniform-limit}.
\end{proof}

\subsection{Convergence to one and the level sets}

Let $N\ge1$, and let $A(x)$ be a symmetric matrix satisfying
\begin{equation}\label{sat:ellipticity}
 a_0|\xi|^2\le \xi\cdot A(x)\xi\le a_1|\xi|^2
 \text{ for }x,\xi\in\mathbb R^N,
\end{equation}
where $a_0,a_1>0$.  Suppose that $A\in C_b^{1,\alpha}(\mathbb R^N)$
and $b\in C_b^\alpha(\mathbb R^N;\mathbb R^N)$ for some
$\alpha\in(0,1)$.  For $\varphi\in C^2(\mathbb R^N)$, we write
\begin{equation}\label{sat:diffusion}
 \mathcal D\varphi=\operatorname{div}(A\nabla\varphi)+b\cdot\nabla\varphi
 =\operatorname{tr}(A D^2\varphi)+q\cdot\nabla\varphi,
 \qquad q=\operatorname{div}A+b,
\end{equation}
where $(\operatorname{div}A)_i=\sum_{j=1}^N\partial_j A_{ji}$.
Set $B_0=\|q\|_{L^\infty(\mathbb R^N)}$.  Let
$\mathbb P_x$ and $\mathbb E_x$ denote probability and expectation for
the diffusion $(X_s)_{s\ge0}$ with generator $\mathcal D$ and
initial point $X_0=x$.  Its transition semigroup is the operator $P_s$ used above. The diffusion representation follows from the positive fundamental solution and It\^o's formula. The only probabilistic estimate used below is proved directly from its martingales.

\begin{lemma}\label{sat:escape}
For every $R>B_0$, $T>0$, and $x\in\mathbb R^N$,
\begin{equation}\label{sat:escape-bound}
 \mathbb P_x\bigl(|X_T-x|\ge RT\bigr)
 \le 2N\exp\left(-\frac{(R-B_0)^2T}{4Na_1}\right).
\end{equation}
\end{lemma}

\begin{proof}
By the diffusion representation associated with \eqref{sat:diffusion},
\begin{equation}\label{sat:martingale-decomposition}
 X_s-x=\int_0^s q(X_r)\,dr+M_s
 \text{ for }s\ge0,
\end{equation}
where $M_s$ is a continuous martingale. Write $\langle M_i\rangle_s$ for the quadratic variation of its $i$th coordinate. For this coordinate,
\eqref{sat:ellipticity} gives
$\langle M_i\rangle_s\le2a_1s$.
The exponential martingale inequality therefore yields
\begin{equation}\label{sat:coordinate-tail}
 \mathbb P_x(|M_i(T)|\ge\rho)
 \le2\exp\left(-\frac{\rho^2}{4a_1T}\right)
 \text{ for }\rho>0\text{ and }i\in\{1,\ldots,N\}.
\end{equation}
Indeed, for $\lambda>0$, the exponential supermartingale gives
$\mathbb P_x(M_i(T)\ge\rho)\le
\exp(-\lambda\rho+\lambda^2a_1T)$;
minimisation in $\lambda$ and the same argument for $-M_i$
prove \eqref{sat:coordinate-tail}.

In view of \eqref{sat:martingale-decomposition}, the event
$|X_T-x|\ge RT$ implies $|M_T|\ge(R-B_0)T$.
At least one coordinate then has absolute value at least
$(R-B_0)T/\sqrt N$.  Applying \eqref{sat:coordinate-tail}
and summing over the coordinates proves \eqref{sat:escape-bound}.
\end{proof}

Suppose that $f(x,s)$ is uniformly continuously differentiable in
$s\in[0,1]$, with
\begin{equation}\label{sat:reaction-assumptions}
 \begin{gathered}
 f(x,0)=f(x,1)=0,
 \qquad \inf_{x\in\mathbb R^N}f(x,s)>0
 \text{ for }0<s<1,\\
 f_u(x,0)\ge c_0>0
 \text{ for }x\in\mathbb R^N.
 \end{gathered}
\end{equation}
Here and below, uniform continuity of $f_u$ includes uniformity in $x$.
Define
\begin{equation}\label{sat:F-and-L}
 F(s)=\inf_{x\in\mathbb R^N}f(x,s)
 \text{ for }s\in[0,1],
 \qquad
 L_0=\sup_{(x,s)\in\mathbb R^N\times[0,1]}|f_u(x,s)|.
\end{equation}
We assume $L_0<\infty$.  By \eqref{sat:F-and-L}, $F$ is Lipschitz
with Lipschitz constant at most $L_0$.  By uniform continuity of
$f_u$ and \eqref{sat:reaction-assumptions}, there exists
$s_0\in(0,1)$ such that
\begin{equation}\label{sat:F-near-zero}
 F(s)\ge\frac{c_0}{2}s
 \text{ for }0\le s\le s_0.
\end{equation}
For $m\in(0,1]$, let $z_m$ be the solution of
\begin{equation}\label{sat:ode}
 z_m'(s)=F(z_m(s))\text{ for }s>0,
 \qquad z_m(0)=m.
\end{equation}

\begin{lemma}\label{sat:ode-growth}
Let $\omega_\epsilon\ge0$ satisfy
$\omega_\epsilon\to0$ as $\epsilon\to0$, and set
$m_\epsilon=\exp(-\omega_\epsilon/\epsilon)$.
For every fixed $\delta>0$,
\begin{equation}\label{sat:ode-limit}
 z_{m_\epsilon}(\delta/\epsilon)\to1
 \text{ as }\epsilon\to0.
\end{equation}
\end{lemma}

\begin{proof}
Fix $\beta\in(s_0,1)$.  By \eqref{sat:reaction-assumptions},
$F$ has a positive minimum on $[s_0,\beta]$.
In view of \eqref{sat:F-near-zero}, the time required by
\eqref{sat:ode} to reach $\beta$ is at most
\begin{equation}\label{sat:hitting-time}
 \frac{2\omega_\epsilon}{c_0\epsilon}+C_1,
 \qquad
 C_1=\int_{s_0}^{\beta}\frac{dr}{F(r)}.
\end{equation}
If $m_\epsilon\ge s_0$, the second term alone bounds that time;
if $m_\epsilon\ge\beta$, the assertion is immediate.
Since $\omega_\epsilon\to0$, the quantity in
\eqref{sat:hitting-time} is smaller than $\delta/\epsilon$
for sufficiently small $\epsilon$.  Consequently
$z_{m_\epsilon}(\delta/\epsilon)\ge\beta$.
Letting $\beta\uparrow1$ proves \eqref{sat:ode-limit}.
\end{proof}

Let $u$ be a bounded classical solution with $0\le u\le1$ of
\begin{equation}\label{sat:nonlinear-equation}
 u_t=\mathcal Du+f(x,u)
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}

\begin{lemma}\label{sat:local-comparison}
Suppose that $t_0\ge0$, $m\in(0,1]$, $T>0$, and $R>B_0$.
If $u(t_0,y)\ge m$ for every $y\in B_{RT}(x)$, then
\begin{equation}\label{sat:local-comparison-bound}
 u(t_0+T,x)
 \ge z_m(T)-2Nm\exp\left[
 \left(L_0-\frac{(R-B_0)^2}{4Na_1}\right)T\right].
\end{equation}
\end{lemma}

\begin{proof}
Set $d(s,y)=z_m(s)-u(t_0+s,y)$ for $0\le s\le T$ and
$y\in\mathbb R^N$, and define
\[
 a(s,y)=\int_0^1
 f_u\bigl(y,u(t_0+s,y)+\tau d(s,y)\bigr)\,d\tau.
\]
The arguments of $f_u$ lie in $[0,1]$, so $|a|\le L_0$.
By \eqref{sat:ode}, \eqref{sat:F-and-L}, and
\eqref{sat:nonlinear-equation},
\begin{equation}\label{sat:difference-inequality}
 d_s-\mathcal Dd-a(s,y)d
 =F(z_m(s))-f(y,z_m(s))\le0
 \text{ for }0<s\le T\text{ and }y\in\mathbb R^N.
\end{equation}
The hypothesis gives
$d(0,y)\le m\mathbf1_{\mathbb R^N\setminus B_{RT}(x)}(y)$.
Here $\mathbf1_E$ denotes the indicator of a measurable set $E$. The nonnegative function
\[
 Z(s,y)=m e^{L_0s}
 P_s\mathbf1_{\mathbb R^N\setminus B_{RT}(x)}(y)
\]
satisfies
$Z_s-\mathcal DZ-aZ=(L_0-a)Z\ge0$.
Global parabolic comparison, applied first to continuous majorants
of the initial indicator and then passed to the limit, gives
$d(s,y)\le Z(s,y)$.  Thus, by \eqref{sat:escape-bound},
\[
 d(T,x)\le m e^{L_0T}
 \mathbb P_x(|X_T-x|\ge RT)
 \le2Nm\exp\left[
 \left(L_0-\frac{(R-B_0)^2}{4Na_1}\right)T\right].
\]
The definition of $d$ now proves \eqref{sat:local-comparison-bound}.
\end{proof}

Let $I:\mathbb R^N\to\mathbb R$ be continuous, convex, and
coercive, and suppose that $\min I<0$.  Define
\begin{equation}\label{sat:W-and-V}
 W=\{v\in\mathbb R^N:I(v)\le0\},
 \qquad V(t,x)=\max\{0,tI(x/t)\}
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
Convexity and the existence of a point where $I<0$ imply
$\operatorname{int}W=\{I<0\}$ and
$W=\overline{\operatorname{int}W}$.
For $\epsilon>0$, set
\begin{equation}\label{sat:logarithmic-scaling}
 v^\epsilon(t,x)
 =-\epsilon\log u(t/\epsilon,x/\epsilon)
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
In the following lemma, strict positivity of $u$ and local uniform
convergence of $v^\epsilon$ are hypotheses.

\begin{lemma}\label{sat:saturation}
Assume that $u>0$ for positive times and that
$v^\epsilon\to V$ locally uniformly on
$(0,\infty)\times\mathbb R^N$ as $\epsilon\to0$.
Then
\begin{equation}\label{sat:interior-limit}
 \lim_{t\to\infty}\inf_{x\in tK}u(t,x)=1
 \text{ for every compact }K\subset\operatorname{int}W.
\end{equation}
\end{lemma}

\begin{proof}
Fix a compact set $K\subset\operatorname{int}W$.
Choose $R>B_0$ so that
\begin{equation}\label{sat:R-choice}
 \frac{(R-B_0)^2}{4Na_1}>L_0+1.
\end{equation}
By compactness of $K$, one may then choose
$\delta\in(0,1/2)$ such that
\begin{equation}\label{sat:neighbourhood-inclusion}
 \frac{K+\overline B_{R\delta}(0)}{1-\delta}
 \subset\operatorname{int}W.
\end{equation}
This inclusion follows directly from the positive distance of $K$
from $\mathbb R^N\setminus\operatorname{int}W$, since
$(y+h)/(1-\delta)-y=(h+\delta y)/(1-\delta)$ for
$y\in K$ and $|h|\le R\delta$.

By \eqref{sat:W-and-V} and \eqref{sat:neighbourhood-inclusion},
$V(1-\delta,z)=0$ for
$z\in K+\overline B_{R\delta}(0)$.
Define
\[
 \omega_\epsilon=
 \max\left\{\epsilon,
 \sup_{z\in K+\overline B_{R\delta}(0)}
 v^\epsilon(1-\delta,z)\right\},
 \qquad
 m_\epsilon=e^{-\omega_\epsilon/\epsilon}.
\]
The assumed local uniform convergence gives
$\omega_\epsilon\to0$.  From
\eqref{sat:logarithmic-scaling}, we therefore obtain
\begin{equation}\label{sat:initial-ball-bound}
 u((1-\delta)/\epsilon,y)\ge m_\epsilon
 \text{ for }x\in K\text{ and }
 y\in B_{R\delta/\epsilon}(x/\epsilon).
\end{equation}
Apply Lemma~\ref{sat:local-comparison} with
$t_0=(1-\delta)/\epsilon$, $T=\delta/\epsilon$,
and centre $x/\epsilon$.  By
\eqref{sat:R-choice} and \eqref{sat:initial-ball-bound},
\begin{equation}\label{sat:final-saturation-bound}
 u(1/\epsilon,x/\epsilon)
 \ge z_{m_\epsilon}(\delta/\epsilon)
      -2N e^{-\delta/\epsilon}
 \text{ for }x\in K.
\end{equation}
Lemma~\ref{sat:ode-growth} shows that the first term on the
right tends to $1$.  The estimate is uniform in $x\in K$.
Putting $t=1/\epsilon$ in
\eqref{sat:final-saturation-bound} proves
\eqref{sat:interior-limit}.
\end{proof}

For the exterior estimate, assume that constants $C_2,C_3>0$
satisfy
\begin{equation}\label{sat:global-tail}
 u(t,x)\le C_2\exp\left(C_3t-\frac{|x|}{\sqrt N}\right)
 \text{ for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
Such an estimate follows by taking the maximum of the finitely many
constants in the exponential supersolutions with parameters
$p\in\{\pm e_1,\ldots,\pm e_N\}$, where $e_i$ is the
$i$th coordinate vector.
For $\theta\in(0,1)$ and $t>0$, define
\begin{equation}\label{sat:level-set-definition}
 E_\theta(t)=\{x\in\mathbb R^N:u(t,x)\ge\theta\}.
\end{equation}
For two nonempty compact sets $E,F\subset\mathbb R^N$, their
Hausdorff distance is
\[
 d_H(E,F)=\max\left\{
 \sup_{x\in E}\operatorname{dist}(x,F),
 \sup_{y\in F}\operatorname{dist}(y,E)\right\}.
\]
Lebesgue measure is denoted by $|\cdot|$.

\begin{lemma}\label{sat:exterior-and-level-sets}
Under the hypotheses of Lemma~\ref{sat:saturation} and
\eqref{sat:global-tail}, one has
\begin{equation}\label{sat:exterior-limit}
 \lim_{t\to\infty}
 \sup_{\operatorname{dist}(x/t,W)\ge\eta}u(t,x)=0
 \text{ for every }\eta>0.
\end{equation}
Moreover, for every $\theta\in(0,1)$, $E_\theta(t)$ is a
nonempty compact set for sufficiently large $t$, and
\begin{equation}\label{sat:level-set-limits}
 d_H(t^{-1}E_\theta(t),W)\to0,
 \qquad
 t^{-N}|E_\theta(t)|\to|W|
 \text{ as }t\to\infty.
\end{equation}
\end{lemma}

\begin{proof}
Choose $M>\sqrt N(C_3+1)$.
By \eqref{sat:global-tail},
\[
 \sup_{|x|\ge Mt}u(t,x)\le C_2e^{-t}
 \text{ for }t>0.
\]
For fixed $\eta>0$, the set
$\{v:|v|\le M,\ \operatorname{dist}(v,W)\ge\eta\}$
is compact and disjoint from $W$.  If it is nonempty, continuity
of $I$ gives a positive minimum $C_4$ on this set.
Local uniform convergence in \eqref{sat:logarithmic-scaling}
then gives
\[
 u(t,tv)\le e^{-C_4t/2}
 \text{ for }|v|\le M,
 \ \operatorname{dist}(v,W)\ge\eta,
 \text{ and all sufficiently large }t.
\]
Together with the preceding bound for $|x|\ge Mt$, this proves
\eqref{sat:exterior-limit}.

Fix $\theta\in(0,1)$.  By continuity of $u$ and
\eqref{sat:global-tail}, the set $E_\theta(t)$ is compact
whenever it is nonempty.  Choose $v_0\in\operatorname{int}W$
and $r_0>0$ such that $\overline B_{r_0}(v_0)\subset W$.
For $\tau\in(0,1)$, set
$W_\tau=(1-\tau)W+\tau v_0$.
Convexity gives
$W_\tau+\overline B_{\tau r_0}(0)\subset W$,
so $W_\tau$ is a compact subset of $\operatorname{int}W$.
By \eqref{sat:interior-limit} and
\eqref{sat:exterior-limit}, for every fixed
$\tau\in(0,1)$ and $\eta>0$,
\begin{equation}\label{sat:level-set-sandwich}
 W_\tau\subset t^{-1}E_\theta(t)
 \subset W+\overline B_\eta(0)
 \text{ for all sufficiently large }t.
\end{equation}
In particular, the level set is eventually nonempty.
The distance from a point $v\in W$ to
$(1-\tau)v+\tau v_0\in W_\tau$ is at most
$\tau\operatorname{diam}W$.
Consequently \eqref{sat:level-set-sandwich}, followed by
$\tau\downarrow0$ and $\eta\downarrow0$, proves the first
limit in \eqref{sat:level-set-limits}.

Taking measures in \eqref{sat:level-set-sandwich} gives
\[
 (1-\tau)^N|W|
 \le\liminf_{t\to\infty}t^{-N}|E_\theta(t)|
 \le\limsup_{t\to\infty}t^{-N}|E_\theta(t)|
 \le|W+\overline B_\eta(0)|.
\]
The outer parallel sets decrease to the compact set $W$ as
$\eta\downarrow0$ and have finite measure.  Continuity of
Lebesgue measure from above, followed by $\tau\downarrow0$,
proves the second limit in \eqref{sat:level-set-limits}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:spreading}]
Proposition~\ref{sp:effective} identifies the function in \eqref{eq:k-definition} with the common upper and lower generalised eigenvalue. Lemma~\ref{sp:convex-body} proves the assertions concerning $W$. By Proposition~\ref{log:convergence}, the logarithmic rescaling converges locally uniformly to $V(t,x)=\max\{0,tI(x/t)\}$. Evaluating that convergence at the scaled time $1$ gives \eqref{eq:main-log-limit}.

Lemma~\ref{sat:saturation} gives \eqref{eq:main-interior}. The estimate \eqref{log:global-exterior-bound} supplies the global tail assumption of Lemma~\ref{sat:exterior-and-level-sets}. That lemma proves \eqref{eq:main-exterior} and both limits in \eqref{eq:main-level-limits}. To check the last uniformity assertion, fix $0<\theta_1\le\theta_2<1$. Interior convergence gives the lower inclusion in \eqref{sat:level-set-sandwich} simultaneously for every $\theta\le\theta_2$, and exterior convergence gives its upper inclusion simultaneously for every $\theta\ge\theta_1$. The Hausdorff and measure estimates in that proof are therefore uniform for $\theta\in[\theta_1,\theta_2]$.

Finally, Lemma~\ref{sp:convex-body} gives the first line of \eqref{eq:support-formula}. For nonempty compact sets $E,F$ and $e\in\mathbb S^{N-1}$,
\[
 \left|\max_{x\in E}x\cdot e-\max_{y\in F}y\cdot e\right|
 \le d_H(E,F).
\]
Applying this inequality with $E=t^{-1}E_\theta(t)$ and $F=W$, and then replacing $e$ by $-e$, proves the projection limits in \eqref{eq:support-formula}, uniformly in $e$.
\end{proof}

\section{Symmetry and periodic shear equations}
\label{sec:symmetry}

\subsection{A potential for the drift}
\label{sp:potential-subsection}

Set
\begin{equation}\label{sp:g}
 g(x)=A(x)^{-1}b(x)
 \quad\text{for }x\in\mathbb R^N.
\end{equation}
The almost periodic functions form an algebra, and inversion is continuous
on the compact set of matrices allowed by \eqref{sp:ellipticity}.
Consequently $g$ is almost periodic whenever $A$ and $b$ are almost
periodic. The mean of $g$ is the vector
\begin{equation}\label{sp:mean}
 \mu=\lim_{R\to\infty}\frac{1}{(2R)^N}
             \int_{[-R,R]^N}g(y)\,dy.
\end{equation}
For an almost periodic function, this limit also holds uniformly after
translation of the cube. This follows first for each trigonometric
polynomial by integrating its nonconstant frequencies, and then for $g$
by uniform approximation.

\begin{lemma}\label{sp:potential}
 Suppose that $g\in C_b^\gamma(\mathbb R^N;\mathbb R^N)$ is almost periodic
 and satisfies
 \begin{equation}\label{sp:curl}
  \partial_i g_j=\partial_j g_i
  \quad\text{in distributions for }i,j\in\{1,\ldots,N\}.
 \end{equation}
 There is a function $\psi\in C_{\mathrm{loc}}^{1,\gamma}(\mathbb R^N)$,
 normalised by $\psi(0)=0$, such that
 \begin{equation}\label{sp:potential-identities}
  \nabla\psi=g-\mu,
  \qquad
  \lim_{|x|\to\infty}\frac{|\psi(x)|}{|x|}=0.
 \end{equation}
\end{lemma}

\begin{proof}
 Let $g_\epsilon$ be a convolution of $g$ with a smooth compactly
 supported mollifier. By \eqref{sp:curl}, $g_\epsilon$ is smooth and
 curl-free. Define
 $\Phi_\epsilon(x)=\int_0^1g_\epsilon(tx)\cdot x\,dt$.
 Differentiating this formula and using
 $\partial_i(g_\epsilon)_j=\partial_j(g_\epsilon)_i$ gives
 $\nabla\Phi_\epsilon=g_\epsilon$. Since
 $g_\epsilon\to g$ uniformly, the functions $\Phi_\epsilon$ converge
 on compact sets, together with their first derivatives, to a function
 $\Phi\in C_{\mathrm{loc}}^{1,\gamma}$ satisfying
 $\Phi(0)=0$ and $\nabla\Phi=g$.

 For $R>0$, define
 \begin{equation}\label{sp:averaged-potential}
  \Phi_R(x)=\frac{1}{(2R)^N}
       \int_{[-R,R]^N}[\Phi(x+y)-\Phi(y)]\,dy
  \quad\text{for }x\in\mathbb R^N.
 \end{equation}
 By \eqref{sp:mean},
 \begin{equation}\label{sp:averaged-gradient}
  \epsilon_R:=\|\nabla\Phi_R-\mu\|_\infty\to0
  \quad\text{as }R\to\infty.
 \end{equation}
 Moreover, $\Phi_R(0)=0$. Since $\Phi$ is Lipschitz with constant
 $\|g\|_\infty$, \eqref{sp:averaged-potential} gives
 \begin{equation}\label{sp:potential-error}
  |\Phi_R(x)-\Phi(x)|\leq2\sqrt N R\|g\|_\infty
  \quad\text{for }x\in\mathbb R^N.
 \end{equation}
 Integrating \eqref{sp:averaged-gradient} along the segment from zero to
 $x$, and then using \eqref{sp:potential-error}, we obtain
 \begin{equation}\label{sp:sublinear-bound}
  |\Phi(x)-\mu\cdot x|
  \leq2\sqrt N R\|g\|_\infty+\epsilon_R|x|
  \quad\text{for }x\in\mathbb R^N.
 \end{equation}
 Fix $R$, divide \eqref{sp:sublinear-bound} by $|x|$, and let
 $|x|\to\infty$. Letting $R\to\infty$ afterwards proves that
 $\psi(x)=\Phi(x)-\mu\cdot x$ satisfies \eqref{sp:potential-identities}.
\end{proof}

\subsection{Reflection of the generalised eigenvalue}
\label{sp:reflection-subsection}

We first establish two facts for a self-adjoint operator. Let
\begin{equation}\label{sp:H}
 \mathcal H=\operatorname{div}(A\nabla)+V_0,
 \qquad \mathcal H_r=e^{r\cdot x}\mathcal H e^{-r\cdot x}
 \quad\text{for }r\in\mathbb R^N,
\end{equation}
where $V_0\in C_b^\gamma(\mathbb R^N)$ is almost periodic. Assume that $A$
and its first derivatives are almost periodic. Proposition~\ref{sp:effective}
applies to $\mathcal H_r$; denote its common generalised eigenvalue by $K(r)$.

\begin{lemma}\label{sp:self-adjoint}
 The function $K$ satisfies
 \begin{equation}\label{sp:even-quadratic}
  K(r)=K(-r),
  \qquad 0\leq K(r)-K(0)\leq a_1|r|^2
  \quad\text{for }r\in\mathbb R^N.
 \end{equation}
\end{lemma}

\begin{proof}
 Fix $r\in\mathbb R^N$ and $\epsilon>0$. By
 \eqref{sp:uniform-cell-limit}, there are bounded positive functions
 $u,v\in\mathcal A$ such that
 \begin{equation}\label{sp:adjoint-tests}
  \mathcal H_ru\leq(K(r)+\epsilon)u,
  \qquad \mathcal H_{-r}v\geq(K(-r)-\epsilon)v
  \quad\text{for }x\in\mathbb R^N.
 \end{equation}
 For $\tau>0$, set $\chi_\tau(x)=\exp(-\tau\rho(x))$, where
 $\rho(x)=(1+|x|^2)^{1/2}$. Integrating by parts gives
 \begin{equation}\label{sp:adjoint-identity}
 \begin{split}
  &\int_{\mathbb R^N}\chi_\tau(v\mathcal H_r u-u\mathcal H_{-r}v)\,dx\\
  &\hspace{1em}=\int_{\mathbb R^N}\chi_\tau uv\,
    A(\nabla\log v-\nabla\log u+2r)\cdot\nabla\log\chi_\tau\,dx.
 \end{split}
 \end{equation}
 To justify \eqref{sp:adjoint-identity}, first multiply $\chi_\tau$ by a
 smooth cutoff supported in $B_{2R}$ and equal to one on $B_R$.
 The functions $u,v$ are bounded, their logarithmic gradients are bounded,
 and $\chi_\tau$ decreases exponentially. Hence every term containing a
 derivative of the outer cutoff tends to zero as $R\to\infty$.
 This proves \eqref{sp:adjoint-identity} using only integrable first-order
 terms.

 Since $|\nabla\log\chi_\tau|\leq\tau$, the absolute value of the
 right-hand side of \eqref{sp:adjoint-identity} is at most
 $C_6\tau\int\chi_\tau uv$. Combining this with
 \eqref{sp:adjoint-tests} yields
 $K(-r)-K(r)\leq2\epsilon+C_6\tau$.
 First let $\tau\downarrow0$, and then let $\epsilon\downarrow0$.
 Repeating the argument with $-r$ proves $K(r)=K(-r)$.
 Convexity from Proposition~\ref{sp:effective} then gives $K(r)\geq K(0)$.

 For the upper bound, choose a bounded positive function $u_0\in\mathcal A$
 such that $\mathcal H u_0\leq(K(0)+\epsilon)u_0$.
 Expanding the gradient of $\zeta/u_0$ and integrating by parts gives
 \begin{equation}\label{sp:ground-state}
 \begin{split}
  \int_{\mathbb R^N}[-\nabla\zeta\cdot A\nabla\zeta+V_0\zeta^2]\,dx
  ={}&-\int_{\mathbb R^N}u_0^2
       \nabla(\zeta/u_0)\cdot A\nabla(\zeta/u_0)\,dx\\
    &+\int_{\mathbb R^N}\frac{\mathcal H u_0}{u_0}\zeta^2\,dx
  \leq(K(0)+\epsilon)\int_{\mathbb R^N}\zeta^2\,dx
 \end{split}
 \end{equation}
 for every $\zeta\in C_c^1(\mathbb R^N)$. Choose a bounded positive
 approximate eigenfunction $u_r\in\mathcal A$ with
 $\mathcal H_ru_r\geq(K(r)-\epsilon)u_r$.
 Multiplying by $\chi^2u_r$ and integrating gives
 \begin{align}
 &(K(r)-\epsilon)\int\chi^2u_r^2\notag\\
 &\quad\leq
 \int[-\nabla(\chi u_r)\cdot A\nabla(\chi u_r)
       +(V_0+r\cdot Ar)\chi^2u_r^2]
 +\int u_r^2\nabla\chi\cdot A\nabla\chi
 +2\int\chi u_r^2Ar\cdot\nabla\chi.\label{sp:weighted-energy}
 \end{align}
 All integrals in \eqref{sp:weighted-energy} are over $\mathbb R^N$.
 The last term follows by combining the first-order term
 $-2Ar\cdot\nabla u_r$ with the zeroth-order term
 $-\operatorname{div}(Ar)u_r$ in $\mathcal H_ru_r$.
 Apply \eqref{sp:ground-state} with $\zeta=\chi u_r$, and then use
 \eqref{sp:ellipticity}. With $\chi=\chi_\tau$, the same outer-cutoff
 argument as above gives
 \begin{equation}\label{sp:quadratic-before-limit}
  K(r)\leq K(0)+2\epsilon+a_1|r|^2
                 +a_1\tau^2+2a_1\tau|r|.
 \end{equation}
 Letting $\tau\downarrow0$ and $\epsilon\downarrow0$ proves the
 remaining inequality in \eqref{sp:even-quadratic}.
\end{proof}

\begin{proposition}\label{sp:reflection}
 Suppose that $A,b,c$ satisfy the standing assumptions, that $A$ and its
 first derivatives are almost periodic, and that $g=A^{-1}b$ satisfies
 \eqref{sp:curl}. Let $\mu$ be defined by \eqref{sp:mean}. Then
 \begin{equation}\label{sp:reflection-identity}
  k(p)=k(\mu-p)
  \quad\text{for }p\in\mathbb R^N,
 \end{equation}
 and
 \begin{equation}\label{sp:centered-quadratic}
  0\leq k(p)-k(\mu/2)\leq a_1|p-\mu/2|^2
  \quad\text{for }p\in\mathbb R^N.
 \end{equation}
\end{proposition}

\begin{proof}
 By Lemma~\ref{sp:potential}, there is a function $\psi$ satisfying
 \eqref{sp:potential-identities}, and
 \begin{equation}\label{sp:drift-potential}
  b=A(\mu+\nabla\psi).
 \end{equation}
 We first prove the assertion when $A,b,c$ are smooth with bounded almost periodic derivatives,
 and $\psi$ is smooth with bounded almost periodic derivatives of positive order.
 Set
 \begin{equation}\label{sp:gauge-definitions}
  \Xi(x)=\frac{\mu\cdot x+\psi(x)}2,
  \qquad
  V_0(x)=c(x)-\frac12\operatorname{div}b(x)
             -\frac14b(x)\cdot A(x)^{-1}b(x).
 \end{equation}
 Since $2A\nabla\Xi=b$, direct differentiation gives
 \begin{equation}\label{sp:gauge}
  \mathcal L(e^{-\Xi}v)=e^{-\Xi}\mathcal H v,
  \qquad \mathcal H=\operatorname{div}(A\nabla)+V_0.
 \end{equation}
 Twisting \eqref{sp:gauge} by $e^{-p\cdot x}$ yields
 \begin{equation}\label{sp:twisted-gauge}
  \mathcal L_p=e^{-\psi/2}\mathcal H_{p-\mu/2}e^{\psi/2}.
 \end{equation}
 By \eqref{sp:potential-identities}, multiplication by $e^{\psi/2}$ and by
 $e^{-\psi/2}$ preserves the class $\mathcal A$. Applying the two
 generalised eigenvalue definitions to \eqref{sp:twisted-gauge}, we
 therefore obtain
 \begin{equation}\label{sp:shifted-K}
  k(p)=K(p-\mu/2).
 \end{equation}
 Lemma~\ref{sp:self-adjoint} now proves
 \eqref{sp:reflection-identity}--\eqref{sp:centered-quadratic} for these
 smooth coefficients.

 To obtain the stated regularity, choose nonnegative smooth mollifiers
 $\rho_j$, supported in $B_{1/j}$ and having integral one, and define
 \begin{equation}\label{sp:smoothing}
  A_j=A*\rho_j,\qquad
  \psi_j=\psi*\rho_j,\qquad
  c_j=c*\rho_j,\qquad
  b_j=A_j(\mu+\nabla\psi_j).
 \end{equation}
 The matrices $A_j$ satisfy \eqref{sp:ellipticity} with the same constants.
 Their derivatives, and the derivatives of $\nabla\psi_j$, are bounded and
 almost periodic. Since $\psi$ has bounded gradient, convolution preserves
 its sublinear growth. The smooth case therefore applies to
 $(A_j,b_j,c_j)$.

 Uniform continuity gives $A_j\to A$, $\operatorname{div}A_j\to
 \operatorname{div}A$, $\nabla\psi_j\to\nabla\psi$ and $c_j\to c$
 uniformly. By \eqref{sp:drift-potential}, $b_j\to b$ uniformly as well.
 Lemma~\ref{sp:coefficient-continuity} consequently gives $k_j\to k$
 locally uniformly. Passing to the limit in
 $k_j(p)=k_j(\mu-p)$ and
 $0\leq k_j(p)-k_j(\mu/2)\leq a_1|p-\mu/2|^2$
 proves the proposition.
\end{proof}

\subsection{Consequences for the spreading set}

Define
\begin{equation}\label{sp:J-lambda}
 \lambda_0=k(\mu/2),\qquad
 K(r)=k(r+\mu/2),\qquad
 J(v)=\sup_{r\in\mathbb R^N}\{r\cdot v-K(r)\}.
\end{equation}
The definition of $K$ in \eqref{sp:J-lambda} applies at the full regularity
of Proposition~\ref{sp:reflection}.

\begin{corollary}\label{sp:rate-symmetry}
 Under the hypotheses of Proposition~\ref{sp:reflection},
 \begin{equation}\label{sp:rate-reflection}
  J(v)=J(-v),\qquad
  I(v)=J(v)+\frac12\mu\cdot v,
  \qquad I(v)-I(-v)=\mu\cdot v
  \quad\text{for }v\in\mathbb R^N.
 \end{equation}
 Moreover,
 \begin{equation}\label{sp:J-bound}
  \min_{p\in\mathbb R^N}k(p)=\lambda_0,
  \qquad
  J(v)\geq-\lambda_0+\frac{|v|^2}{4a_1}
  \quad\text{for }v\in\mathbb R^N.
 \end{equation}
\end{corollary}

\begin{proof}
 By \eqref{sp:reflection-identity}, $K$ is even. Its Legendre transform
 $J$ is therefore even. Substituting $p=r+\mu/2$ in \eqref{sp:I-W} proves
 the other identities in \eqref{sp:rate-reflection}.
 The first conclusion of \eqref{sp:J-bound} follows directly from
 \eqref{sp:centered-quadratic}. The upper bound
 $K(r)\leq\lambda_0+a_1|r|^2$, followed by the choice
 $r=v/(2a_1)$ in \eqref{sp:J-lambda}, gives the second conclusion.
\end{proof}

\begin{proposition}\label{sp:location}
 Under the hypotheses of Proposition~\ref{sp:reflection}, assume in addition that $\inf c>0$. Every $v\in{W}$ satisfies
 \begin{equation}\label{sp:location-bound}
  \mu\cdot v\leq2\lambda_0-\frac{|v|^2}{2a_1}.
 \end{equation}
 If $\lambda_0>0$, then $0\in\operatorname{int}{W}$.
 If $\lambda_0=0$, then $0\in\partial{W}$, $\mu\ne0$, and
 ${W}\cap\{v:\mu\cdot v=0\}=\{0\}$.
 If $\lambda_0<0$, then ${W}$ lies in the halfspace
 $\{v:\mu\cdot v\leq2\lambda_0\}$.
\end{proposition}

\begin{proof}
 For $v\in{W}$, \eqref{sp:rate-reflection} and
 \eqref{sp:J-bound} give
 $0\geq I(v)\geq-\lambda_0+|v|^2/(4a_1)+\mu\cdot v/2$.
 This is \eqref{sp:location-bound}. Also
 $I(0)=-\min k=-\lambda_0$. The first two location assertions now follow
 from \eqref{sp:interior}. In the case $\lambda_0=0$, the inequality
 \eqref{sp:location-bound} shows that the supporting hyperplane
 $\mu\cdot v=0$ meets ${W}$ only at zero.
 Here $\mu\ne0$, since $\mu=0$ would give
 $\lambda_0=k(0)\geq\inf c>0$. The last assertion is immediate from
 \eqref{sp:location-bound}.
\end{proof}

For $e\in\mathbb S^{N-1}$ such that $\mathbb Re$ meets
$\operatorname{int}{W}$, define the numbers $a_e<b_e$ by
\begin{equation}\label{sp:line-section}
 {W}\cap\mathbb Re=\{se:a_e\leq s\leq b_e\},
 \qquad \omega^+(e)=b_e,\qquad\omega^-(e)=-a_e.
\end{equation}
\begin{proposition}\label{sp:directional-comparison}
 Under the hypotheses of Proposition~\ref{sp:location}, every direction
 admitted in \eqref{sp:line-section} satisfies
 \begin{equation}\label{sp:directional-law}
  \omega^+(e)+\omega^-(e)>0,
  \qquad
  \operatorname{sgn}(\omega^-(e)-\omega^+(e))
       =\operatorname{sgn}(\mu\cdot e).
 \end{equation}
 If $\mu=0$, then $h_W(e)=h_W(-e)$ for every $e\in\mathbb S^{N-1}$.
 If $\mu\ne0$ and $e_0=\mu/|\mu|$, then $h_W(-e_0)>h_W(e_0)$.
\end{proposition}

\begin{proof}
 The first inequality in \eqref{sp:directional-law} is $b_e-a_e>0$.
 By continuity of $I$ and the definition of the endpoints,
 $I(a_ee)=I(b_ee)=0$. Thus \eqref{sp:rate-reflection} gives
 \begin{equation}\label{sp:endpoint-identity}
  J(b_ee)-J(a_ee)=-\frac{\mu\cdot e}{2}(b_e-a_e).
 \end{equation}
 The function $s\mapsto J(se)$ is even and convex, and hence is
 nondecreasing as $|s|$ increases. If $\mu\cdot e>0$, the right-hand side
 of \eqref{sp:endpoint-identity} is negative. Therefore $|b_e|<|a_e|$,
 which gives $a_e+b_e<0$ and
 $\omega^-(e)>\omega^+(e)$. The same argument with the inequalities
 reversed applies when $\mu\cdot e<0$. If $\mu\cdot e=0$, the sublevel
 set of $s\mapsto I(se)=J(se)$ is symmetric, so $a_e=-b_e$.
 This proves \eqref{sp:directional-law}.

 If $\mu=0$, \eqref{sp:rate-reflection} makes $I$ even; consequently
 ${W}=-{W}$ and $h_W(e)=h_W(-e)$.
 Suppose now that $\mu\ne0$, and put $M=|\mu|$.
 Evenness and convexity of $K$ imply
 \begin{equation}\label{sp:negative-ray-positive}
  k(-\lambda e_0)=K((\lambda+M/2)e_0)
       \geq K((M/2)e_0)=k(0)>0
  \quad\text{for }\lambda>0.
 \end{equation}
 Choose a minimiser $\lambda_->0$ in \eqref{sp:support-formula} for
 $h_W(-e_0)$. By \eqref{sp:reflection-identity},
 $k((\lambda_-+M)e_0)=k(-\lambda_-e_0)$.
 Applying \eqref{sp:support-formula} in the opposite direction gives
 \begin{equation}\label{sp:support-strict}
  h_W(e_0)\leq
  \frac{k((\lambda_-+M)e_0)}{\lambda_-+M}
  =\frac{\lambda_-}{\lambda_-+M}h_W(-e_0)<h_W(-e_0),
 \end{equation}
 where the strict inequality follows from
 \eqref{sp:negative-ray-positive}.
\end{proof}

\begin{lemma}\label{geom:line-limits}
Assume the hypotheses of Theorem~\ref{thm:spreading}. Let $e\in\mathbb S^{N-1}$ satisfy $\mathbb R e\cap\operatorname{int}W\ne\varnothing$, and let $a_e,b_e$ be defined by \eqref{eq:line-section}. Then the level-set endpoints in \eqref{eq:line-level-endpoints} are well defined for all sufficiently large $t$ and satisfy \eqref{eq:main-line-limits} for every $\theta\in(0,1)$.
\end{lemma}

\begin{proof}
Choose $s_0\in(a_e,b_e)$ with $s_0e\in\operatorname{int}W$. If $a_e<s<s_0$, the point $se$ lies on the open segment between $a_ee$ and $s_0e$. Convexity, together with a ball about $s_0e$ contained in $W$, shows that $se\in\operatorname{int}W$. Applying the same argument between $s_0e$ and $b_ee$ proves
\begin{equation}\label{geom:line-interior}
 se\in\operatorname{int}W\quad\text{for }a_e<s<b_e.
\end{equation}
Fix $\delta\in(0,(b_e-a_e)/2)$. By \eqref{geom:line-interior} and \eqref{eq:main-interior}, both points $t(a_e+\delta)e$ and $t(b_e-\delta)e$ belong to $E_\theta(t)$ for all sufficiently large $t$. Thus the intersection with the line is eventually nonempty.

The closed set
$\{se:s\le a_e-\delta\text{ or }s\ge b_e+\delta\}$
has positive distance from $W$. Indeed, its intersection with a large ball is compact and disjoint from $W$, and its remaining points have distance tending to infinity because $W$ is bounded. Applying \eqref{eq:main-exterior} therefore excludes this set from $t^{-1}E_\theta(t)$ for all sufficiently large $t$. The compactness of $E_\theta(t)$ now gives
\[
 a_e-\delta<\frac{\ell_\theta(t,e)}t\le a_e+\delta,
 \qquad
 b_e-\delta\le\frac{r_\theta(t,e)}t<b_e+\delta
 \quad\text{for all sufficiently large }t.
\]
Letting $\delta\downarrow0$ proves the lemma.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:symmetry}]
Lemma~\ref{sp:potential} applies to the vector field $g$ in \eqref{eq:g-mu} and gives a potential with sublinear growth. Proposition~\ref{sp:reflection} then proves \eqref{eq:main-reflection}. By Corollary~\ref{sp:rate-symmetry}, its Legendre transform satisfies \eqref{eq:main-dual-reflection} and \eqref{eq:main-J-bound}. Proposition~\ref{sp:directional-comparison} gives \eqref{eq:main-sign-law}, central symmetry when $\mu=0$, and \eqref{eq:main-support-bias} when $\mu\ne0$. The strict inequality in \eqref{eq:main-support-bias} also proves that $W=-W$ implies $\mu=0$. Proposition~\ref{sp:location} proves the three alternatives concerning the origin. Finally, Lemma~\ref{geom:line-limits} identifies the two geometric endpoints with the observed line-section velocities of every positive level set, proving \eqref{eq:main-line-limits}.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:mean-smallness}]
Putting $p=0$ in \eqref{sp:centered-quadratic} gives the first inequality in \eqref{eq:mean-smallness}. The constant test function and the lower eigenvalue characterisation give $k(0)\ge\inf c$, which proves the second inequality. Under the stated strict inequality, \eqref{eq:mean-smallness} yields $\lambda_0>0$. Theorem~\ref{thm:symmetry} therefore gives $0\in\operatorname{int}W$. A ball about the origin contained in $W$ then implies $a_e<0<b_e$ for every $e\in\mathbb S^{N-1}$, proving the asserted positivity.
\end{proof}

\subsection{Constant coefficients}

The two geometric measurements can be evaluated directly when $A$ and $b$ are constant and $f(x,s)=cs(1-s)$ with $c>0$. The constant test function is an eigenfunction of every $\mathcal L_p$, so the two eigenvalue characterisations give
\begin{equation}\label{geom:constant-k}
 k(p)=p\cdot Ap-b\cdot p+c
 \quad\text{for }p\in\mathbb R^N.
\end{equation}
Completing the square in the definition of $I$ yields
\begin{equation}\label{geom:constant-I}
 I(v)=\frac14(v+b)\cdot A^{-1}(v+b)-c,
 \qquad
 W=\{v:(v+b)\cdot A^{-1}(v+b)\le4c\}.
\end{equation}
Thus $W$ is an ellipsoid centred at $-b$. Formula \eqref{eq:support-formula}, or direct optimisation over this ellipsoid, gives
\begin{equation}\label{geom:constant-support}
 h_W(e)=2\sqrt{c\,e\cdot Ae}-b\cdot e
 \quad\text{for }e\in\mathbb S^{N-1}.
\end{equation}

For a direction whose line meets $\operatorname{int}W$, put
\begin{equation}\label{geom:constant-parameters}
 d_e=e\cdot A^{-1}e,
 \qquad m_e=(A^{-1}b)\cdot e,
 \qquad D_e=m_e^2-d_e(b\cdot A^{-1}b-4c).
\end{equation}
The line-intersection assumption is exactly $D_e>0$. Substitution of $v=se$ into \eqref{geom:constant-I} gives
\begin{equation}\label{geom:constant-roots}
 a_e=\frac{-m_e-\sqrt{D_e}}{d_e},
 \qquad b_e=\frac{-m_e+\sqrt{D_e}}{d_e}.
\end{equation}
Consequently,
\begin{equation}\label{geom:two-comparisons}
 \omega^-(e)-\omega^+(e)=\frac{2(A^{-1}b)\cdot e}{e\cdot A^{-1}e},
 \qquad h_W(-e)-h_W(e)=2b\cdot e.
\end{equation}
The first formula is the line-section comparison in \eqref{eq:main-sign-law}; the second is the comparison of the extreme projections. Both follow from the same ellipsoid in \eqref{geom:constant-I}.

\subsection{Periodic shear flows}

Let $N\ge2$, let $e_1=(1,0,\ldots,0)\in\mathbb R^N$, and write $y=x_2$. Throughout this section, the period in each coordinate is $2\pi$. For a periodic integrable function $g:\mathbb R\to\mathbb R$, define
\begin{equation}\label{sh:average}
 \langle g\rangle=\frac1{2\pi}\int_0^{2\pi}g(y)\,dy.
\end{equation}
Let $Q_0$ and $R_0$ be smooth, even, $2\pi$-periodic functions satisfying $\langle Q_0\rangle=0$ and $\min R_0>0$. Given $\epsilon\in\mathbb R$, consider
\begin{equation}\label{sh:general-model}
 u_t=\Delta u+\epsilon Q_0(x_2)u_{x_1}+R_0(x_2)u(1-u)
 \quad\text{for }t>0\text{ and }x\in\mathbb R^N.
\end{equation}
We write $k(p)$ for the common generalised principal eigenvalue associated with the linearisation of \eqref{sh:general-model} at zero. The positive periodic eigenfunction gives the same value of $k(p)$, since it belongs to the admissible class for both generalised eigenvalues. Define
\begin{equation}\label{sh:body-speeds}
 \begin{aligned}
 {W}&=\{v\in\mathbb R^N:p\cdot v\le k(p)
                      \text{ for every }p\in\mathbb R^N\},\\
 c_+&=\min_{\lambda>0}\frac{k(\lambda e_1)}{\lambda},
 &c_-&=\min_{\lambda>0}\frac{k(-\lambda e_1)}{\lambda}.
 \end{aligned}
\end{equation}
Theorem~\ref{thm:spreading} identifies ${W}$ with the limiting set of velocities for compactly supported initial values.

\begin{lemma}\label{sh:reduction}
For the coefficients in \eqref{sh:general-model}, the eigenvalue $k(p)$ is the unique value admitting a positive periodic solution of
\begin{equation}\label{sh:reduced-cell}
 \phi''-2p_2\phi'
 +\bigl(|p|^2+R_0(y)-\epsilon p_1Q_0(y)\bigr)\phi=k(p)\phi
 \quad\text{for }y\in\mathbb R.
\end{equation}
Moreover,
\begin{equation}\label{sh:quadratic-lower}
 k(p)\ge |p|^2+\langle R_0\rangle
 \quad\text{for }p\in\mathbb R^N,
\end{equation}
and
\begin{equation}\label{sh:transverse-minimum}
 k(p)\ge k(p_1e_1)+\sum_{j=3}^Np_j^2
 \quad\text{for }p\in\mathbb R^N.
\end{equation}
Here the sum equals zero when $N=2$. The intersection of ${W}$ with $\mathbb Re_1$ is $[-c_-,c_+]e_1$, and
\begin{equation}\label{sh:support-equality}
 \max_{v\in{W}}v\cdot e_1=c_+,
 \qquad
 \max_{v\in{W}}(-v\cdot e_1)=c_-.
\end{equation}
\end{lemma}

\begin{proof}
A positive periodic eigenfunction can be obtained from the discounted construction. Uniqueness of its bounded discounted solution makes that solution periodic. After subtracting its value at the origin, the uniform gradient estimate bounds it on the period cell. Elliptic compactness as the discount tends to zero then gives a positive periodic eigenfunction. Uniqueness after normalisation follows from the strong maximum principle applied to the quotient of two positive eigenfunctions.

The twisted linear operator for \eqref{sh:general-model} is
\begin{equation}\label{sh:full-cell}
 L_p=\Delta-2p\cdot D+\epsilon Q_0(x_2)\partial_{x_1}
       +|p|^2-\epsilon p_1Q_0(x_2)+R_0(x_2).
\end{equation}
Normalise its positive periodic eigenfunction to have integral one over the period cell. Translation in any coordinate other than $x_2$ preserves \eqref{sh:full-cell} and this normalisation. Uniqueness therefore makes the eigenfunction independent of those coordinates, which proves \eqref{sh:reduced-cell}.

Set $h=\log\phi$. Dividing \eqref{sh:reduced-cell} by $\phi$ and taking the average defined in \eqref{sh:average} gives
\begin{equation}\label{sh:logarithmic-average}
 k(p)=|p|^2+\langle R_0\rangle+\langle|h'|^2\rangle.
\end{equation}
Indeed, periodicity gives $\langle h'\rangle=\langle h''\rangle=0$, and $\langle Q_0\rangle=0$. Formula~\eqref{sh:quadratic-lower} follows from \eqref{sh:logarithmic-average}.

Since $Q_0$ and $R_0$ are even, the substitution $y\mapsto-y$ in \eqref{sh:reduced-cell} changes $p_2$ to $-p_2$ and preserves its principal eigenvalue. Convexity of $k$ consequently gives
\[
 k(p_1,0,p_3,\ldots,p_N)
 \le\tfrac12 k(p_1,p_2,p_3,\ldots,p_N)
     +\tfrac12 k(p_1,-p_2,p_3,\ldots,p_N).
\]
By \eqref{sh:reduced-cell}, the left side equals $k(p_1e_1)+\sum_{j=3}^Np_j^2$. This proves \eqref{sh:transverse-minimum}.

The lower bound \eqref{sh:quadratic-lower} shows that $c_\pm\ge2\sqrt{\langle R_0\rangle}>0$ and that the minima in \eqref{sh:body-speeds} are attained. For $p_1>0$, their definition and \eqref{sh:transverse-minimum} give $p_1c_+\le k(p_1e_1)\le k(p)$. For $p_1\le0$, positivity of $c_+$ and \eqref{sh:quadratic-lower} give $p_1c_+\le0<k(p)$. Hence $c_+e_1\in{W}$. The same argument gives $-c_-e_1\in{W}$.

Conversely, applying the inequalities defining ${W}$ to $p=\lambda e_1$ and $p=-\lambda e_1$ yields $-c_-\le v\cdot e_1\le c_+$ for every $v\in{W}$. Convexity now proves the line-section assertion and \eqref{sh:support-equality}.
\end{proof}

\subsubsection{Dependence on the reaction}

Let $r_0>0$, $|\eta|<r_0$, and $\epsilon\in\mathbb R$. We take $Q_0(y)=\cos y$ and $R_0(y)=r_0+\eta\cos y$ in \eqref{sh:general-model}, obtaining \eqref{eq:shear-model}. Write $k_{\eta,\epsilon}$, $c_+(\eta,\epsilon)$ and $c_-(\eta,\epsilon)$ for the corresponding quantities in \eqref{sh:body-speeds}. The eigenvalue $\mu_1(s)$ in \eqref{eq:cosine-eigenvalue} satisfies
\begin{equation}\label{sh:cosine-eigenvalue}
 \phi''+s\cos y\,\phi=\mu_1(s)\phi
 \quad\text{for }y\in\mathbb R,
 \qquad \phi(y+2\pi)=\phi(y)>0.
\end{equation}

\begin{lemma}\label{sh:cosine-monotonicity}
The function $\mu_1$ is even and convex, satisfies $\mu_1(0)=0$, and is strictly increasing on $[0,\infty)$.
\end{lemma}

\begin{proof}
Let $H^j_{\mathrm{per}}(0,2\pi)$ denote the Sobolev space of $2\pi$-periodic functions with square-integrable weak derivatives of order at most $j$, where $j$ is a nonnegative integer. Write $L^2_{\mathrm{per}}=H^0_{\mathrm{per}}$. The Rayleigh formula for \eqref{sh:cosine-eigenvalue} reads
\begin{equation}\label{sh:rayleigh}
 \mu_1(s)=\sup_{\phi\in H^1_{\mathrm{per}}(0,2\pi)\setminus\{0\}}
 \frac{-\langle|\phi'|^2\rangle+s\langle\cos y\,\phi^2\rangle}
      {\langle\phi^2\rangle}.
\end{equation}
Each quotient is affine in $s$, so \eqref{sh:rayleigh} gives convexity. The translation $y\mapsto y+\pi$ changes $s$ to $-s$ in \eqref{sh:cosine-eigenvalue}; hence $\mu_1$ is even. At $s=0$, the constant eigenfunction gives $\mu_1(0)=0$.

For $a\in\mathbb R$, substitution of $\phi(y)=1+a\cos y$ into \eqref{sh:rayleigh} gives
\begin{equation}\label{sh:positive-eigenvalue}
 \mu_1(s)\ge\frac{sa-a^2/2}{1+a^2/2}.
\end{equation}
Taking $a=s$ in \eqref{sh:positive-eigenvalue} proves $\mu_1(s)>0$ for $s\ne0$. If $0\le s<t$, convexity and $\mu_1(0)=0$ give $\mu_1(s)\le(s/t)\mu_1(t)<\mu_1(t)$. This establishes the strict increase.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:shear}]
For $p>0$, Lemma~\ref{sh:reduction} and \eqref{sh:cosine-eigenvalue} give
\begin{equation}\label{sh:exact-eigenvalues}
 k_{\eta,\epsilon}(pe_1)=p^2+r_0+\mu_1(\eta-\epsilon p),
 \qquad
 k_{\eta,\epsilon}(-pe_1)=p^2+r_0+\mu_1(\eta+\epsilon p).
\end{equation}
Consequently,
\begin{equation}\label{sh:exact-speeds}
 \begin{aligned}
 c_+(\eta,\epsilon)&=\min_{p>0}
      \frac{p^2+r_0+\mu_1(\eta-\epsilon p)}p,\\
 c_-(\eta,\epsilon)&=\min_{p>0}
      \frac{p^2+r_0+\mu_1(\eta+\epsilon p)}p.
 \end{aligned}
\end{equation}
Suppose first that $\eta\epsilon>0$. Since
\[
 |\eta+\epsilon p|^2-|\eta-\epsilon p|^2=4\eta\epsilon p>0
 \quad\text{for }p>0,
\]
Lemma~\ref{sh:cosine-monotonicity} implies $\mu_1(\eta+\epsilon p)>\mu_1(\eta-\epsilon p)$. Let $p_-$ attain the second minimum in \eqref{sh:exact-speeds}. Evaluating the first quotient at $p_-$ yields
\[
 c_-(\eta,\epsilon)
 >\frac{p_-^2+r_0+\mu_1(\eta-\epsilon p_-)}{p_-}
 \ge c_+(\eta,\epsilon).
\]
The same argument with the inequalities reversed treats $\eta\epsilon<0$. When $\eta\epsilon=0$, evenness of $\mu_1$ makes the two quotients identical. We have therefore proved
\begin{equation}\label{sh:exact-ordering}
 \operatorname{sgn}\bigl(c_-(\eta,\epsilon)-c_+(\eta,\epsilon)\bigr)
 =\operatorname{sgn}(\eta\epsilon).
\end{equation}
By Lemma~\ref{sh:reduction}, these values describe both the line section and the support of the spreading set in the directions $\pm e_1$. For $|v|\le2\sqrt{r_0}$ and every $p\in\mathbb R^N$, \eqref{sh:quadratic-lower} gives $p\cdot v\le |p|^2+r_0\le k_{\eta,\epsilon}(p)$. The definition \eqref{sh:body-speeds} therefore places the closed ball of radius $2\sqrt{r_0}$ inside ${W}$. Finally, evenness of $\mu_1$ in \eqref{sh:exact-speeds} gives $c_+(-\eta,\epsilon)=c_-(\eta,\epsilon)$ and $c_-(-\eta,\epsilon)=c_+(\eta,\epsilon)$, proving the asserted reversal for a fixed drift.
\end{proof}

\subsubsection{A constant reaction}

Fix $r>0$ and $\beta\in\mathbb R$. The function $Q$ in \eqref{eq:two-mode-q} is
\begin{equation}\label{sh:two-harmonics}
 Q(y)=\cos y+\beta\cos2y
 \quad\text{for }y\in\mathbb R.
\end{equation}
We now take $Q_0=Q$ and $R_0(y)=r$ in \eqref{sh:general-model}, obtaining \eqref{eq:two-mode-model}. Denote by $\Lambda_\beta(s)$ the principal periodic eigenvalue of $\partial_{yy}+s Q(y)$, and by $c_\pm(\epsilon)$ the quantities in \eqref{sh:body-speeds} for these coefficients.

\begin{lemma}\label{sh:analytic-expansion}
The function $\Lambda_\beta$ is real analytic near zero, and
\begin{equation}\label{sh:lambda-expansion}
 \Lambda_\beta(s)=A_\beta s^2+B_\beta s^3+O(s^4)
 \quad\text{as }s\to0,
\end{equation}
where
\begin{equation}\label{sh:coefficients}
 A_\beta=\frac12+\frac{\beta^2}8,
 \qquad B_\beta=\frac{3\beta}8.
\end{equation}
The remainder in \eqref{sh:lambda-expansion} can be differentiated any fixed number of times within its interval of analyticity.
\end{lemma}

\begin{proof}
Normalise the positive eigenfunction by $\langle\phi_s\rangle=1$ and write $\phi_s=1+w_s$, with $\langle w_s\rangle=0$. Consider the analytic map
\[
 (s,w,\lambda)\longmapsto
 \bigl(w''+s Q(1+w)-\lambda(1+w),\langle w\rangle\bigr)
\]
from $\mathbb R\times H^2_{\mathrm{per}}(0,2\pi)\times\mathbb R$ to $L^2_{\mathrm{per}}(0,2\pi)\times\mathbb R$. Its derivative in $(w,\lambda)$ at $(0,0,0)$ sends $(h,\ell)$ to $(h''-\ell,\langle h\rangle)$. Given a target $(g,a)$, taking $\ell=-\langle g\rangle$ and solving $h''=g-\langle g\rangle$, $\langle h\rangle=a$, gives a unique solution. The derivative is therefore an isomorphism.

By the analytic implicit function theorem, $w_s$ and $\lambda_s$ are real analytic near zero. The embedding $H^2_{\mathrm{per}}(0,2\pi)\subset C^1_{\mathrm{per}}(0,2\pi)$ ensures $1+w_s>0$ when $|s|$ is sufficiently small. Hence $\lambda_s=\Lambda_\beta(s)$.

Write
\begin{equation}\label{sh:eigenfunction-expansion}
 \phi_s=1+s\phi_1+s^2\phi_2+O(s^3)
 \quad\text{in }H^2_{\mathrm{per}}(0,2\pi),
 \qquad \langle\phi_1\rangle=\langle\phi_2\rangle=0.
\end{equation}
Averaging the eigenvalue equation gives $\Lambda_\beta(s)=s\langle Q\phi_s\rangle$. Since $\langle Q\rangle=0$, the coefficients of $s$ and $s^2$ in that equation yield
\begin{equation}\label{sh:first-correction}
 -\phi_1''=Q,
 \qquad
 \phi_1(y)=\cos y+\frac\beta4\cos2y,
\end{equation}
and
\begin{equation}\label{sh:second-correction}
 A_\beta=\langle Q\phi_1\rangle,
 \qquad
 -\phi_2''=Q\phi_1-A_\beta,
 \qquad
 B_\beta=\langle Q\phi_2\rangle.
\end{equation}
By \eqref{sh:first-correction}, orthogonality of the trigonometric functions gives $A_\beta=1/2+\beta^2/8$. Integrating by parts in \eqref{sh:second-correction} then gives
\begin{equation}\label{sh:cubic-integral}
 B_\beta
 =\langle(-\phi_1'')\phi_2\rangle
 =\langle\phi_1(-\phi_2'')\rangle
 =\langle Q\phi_1^2\rangle.
\end{equation}
The averages of $\cos^3y$, $\cos y\cos^2 2y$, and $\cos^3 2y$ vanish, while $\langle\cos^2y\cos2y\rangle=1/4$. Substitution of \eqref{sh:first-correction} into \eqref{sh:cubic-integral} consequently gives
\[
 B_\beta=\left(\beta+\frac\beta2\right)\frac14
          =\frac{3\beta}8.
\]
This proves \eqref{sh:coefficients}; analyticity supplies the stated remainder.
\end{proof}

\begin{lemma}\label{sh:minimiser}
For all sufficiently small $|\epsilon|$, the function
\begin{equation}\label{sh:quotient}
 F_\epsilon(p)=p+\frac rp+\frac{\Lambda_\beta(-\epsilon p)}p
 \quad\text{for }p>0
\end{equation}
has a unique minimiser $p_\epsilon$. It is real analytic in $\epsilon$ and satisfies
\begin{equation}\label{sh:minimiser-expansion}
 p_\epsilon=\sqrt r-\frac{A_\beta\sqrt r}{2}\epsilon^2
                 +B_\beta r\epsilon^3+O(\epsilon^4)
 \quad\text{as }\epsilon\to0.
\end{equation}
\end{lemma}

\begin{proof}
The Rayleigh formula and $\langle Q\rangle=0$ give
\begin{equation}\label{sh:lambda-bound}
 0\le\Lambda_\beta(s)\le |s|\|Q\|_{L^\infty(0,2\pi)}
 \quad\text{for }s\in\mathbb R.
\end{equation}
In view of \eqref{sh:quotient} and \eqref{sh:lambda-bound},
\[
 p+\frac rp\le F_\epsilon(p)
 \le p+\frac rp+|\epsilon|\|Q\|_{L^\infty(0,2\pi)}.
\]
The lower bound tends to infinity at both endpoints of $(0,\infty)$, so a minimiser exists. Comparing its value with $F_\epsilon(\sqrt r)$ confines every minimiser to a fixed compact subinterval when $|\epsilon|\le1$. The same bounds imply $p_\epsilon\to\sqrt r$ as $\epsilon\to0$.

The Rayleigh formula makes $\Lambda_\beta$ convex. Thus $p\mapsto p^2+r+\Lambda_\beta(-\epsilon p)$ is strictly convex. If two distinct points minimised \eqref{sh:quotient} with common value $c$, strict convexity would place its numerator below the line $p\mapsto cp$ between these points, contradicting the definition of $c$. The minimiser is therefore unique.

Near $(\epsilon,p)=(0,\sqrt r)$, Lemma~\ref{sh:analytic-expansion} gives analyticity of $F_\epsilon$. The critical-point equation is
\begin{equation}\label{sh:critical-equation}
 p\,\partial_p\bigl(p^2+r+\Lambda_\beta(-\epsilon p)\bigr)
 -\bigl(p^2+r+\Lambda_\beta(-\epsilon p)\bigr)=0.
\end{equation}
Its derivative with respect to $p$ at $(0,\sqrt r)$ is $2\sqrt r>0$. The analytic implicit function theorem and uniqueness of the minimiser therefore give an analytic function $p_\epsilon$.

By \eqref{sh:lambda-expansion}, equation~\eqref{sh:critical-equation} becomes
\[
 p^2-r+A_\beta\epsilon^2p^2-2B_\beta\epsilon^3p^3
 +O(\epsilon^4)=0,
\]
with the remainder uniform for $p$ in a neighbourhood of $\sqrt r$. Equating the coefficients of $\epsilon^2$ and $\epsilon^3$ proves \eqref{sh:minimiser-expansion}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:cubic}]
By Lemma~\ref{sh:reduction}, the two axial eigenvalues satisfy
\[
 k_\epsilon(pe_1)=p^2+r+\Lambda_\beta(-\epsilon p),
 \qquad
 k_\epsilon(-pe_1)=p^2+r+\Lambda_\beta(\epsilon p)
 \quad\text{for }p>0.
\]
Therefore $c_+(\epsilon)=F_\epsilon(p_\epsilon)$ and $c_-(\epsilon)=c_+(-\epsilon)$. Substitution of \eqref{sh:lambda-expansion} and \eqref{sh:minimiser-expansion} into \eqref{sh:quotient} yields
\begin{equation}\label{sh:speed-expansion}
 c_+(\epsilon)=2\sqrt r+A_\beta\sqrt r\,\epsilon^2
                       -B_\beta r\epsilon^3+O(\epsilon^4)
 \quad\text{as }\epsilon\to0.
\end{equation}
Indeed, the first derivative of $p+r/p$ vanishes at $p=\sqrt r$, so its change under \eqref{sh:minimiser-expansion} is $O(\epsilon^4)$. The other terms in \eqref{sh:quotient} give the displayed quadratic and cubic coefficients.

By Lemma~\ref{sh:minimiser}, $c_+$ is analytic near zero. Hence $c_+(-\epsilon)-c_+(\epsilon)$ is odd, and \eqref{sh:speed-expansion} gives
\begin{equation}\label{sh:asymmetric-expansion}
 c_-(\epsilon)-c_+(\epsilon)
 =2B_\beta r\epsilon^3+O(\epsilon^5)
 =\frac{3\beta r}{4}\epsilon^3+O(\epsilon^5)
 \quad\text{as }\epsilon\to0.
\end{equation}
For fixed $\beta\ne0$, the leading coefficient in \eqref{sh:asymmetric-expansion} determines the sign for all sufficiently small nonzero $\epsilon$. Lemma~\ref{sh:reduction} identifies these quantities with the two axial ray and support speeds, completing the proof.
\end{proof}

\end{document}